\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[top=0.73in,bottom=0.73in,left=0.80in,right=0.80in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{ProvedGreen}{RGB}{27,120,55}
\definecolor{PriorGreen}{RGB}{208,236,204}
\definecolor{DisprovedRed}{RGB}{178,24,43}
\definecolor{DisprovedRedLight}{RGB}{252,216,202}
\definecolor{OpenGray}{RGB}{115,115,115}
\definecolor{OpenGrayLight}{RGB}{234,234,234}
\definecolor{CurveBlue}{RGB}{33,102,172}
\definecolor{CurveBlueLight}{RGB}{224,238,248}
\definecolor{AccentGold}{RGB}{168,94,0}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\GG}{\Gamma}
\newcommand{\one}{\vec{1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\te}{\tilde{e}}

\title{\bfseries The Blekherman--Lindberg--Shu (2023) conjecture on hook-shaped symmetric hyperbolic polynomials is true}
\author{Dave Goel}
\date{\href{https://doi.org/10.5281/zenodo.24945582}{December 7, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/IJXRD.QZNKR}{mathpreprints.org/IJXRD.QZNKR}}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\thispagestyle{empty}
\enlargethispage{36pt}
\vspace{-10pt}

\begin{abstract}
We prove the Blekherman--Lindberg--Shu (2023) conjecture on hook-shaped symmetric hyperbolic polynomials and diagonal $0$-sum hyperbolicity preservers, previously established only for degrees $d \le 4$ via diagonal extension. Fix $d \ge 1$ and $n \ge d$, and let $\mathbf{e}_1 := (1,0,\dots,0) \in \RR^n$. A hook-shaped symmetric polynomial $p$ in $n$ variables with $p(\one) \neq 0$ is hyperbolic with respect to $\one$ if and only if the single univariate coordinate slice $t \mapsto p\bigl(\mathbf{e}_1 + (t - \tfrac{1}{n})\one\bigr)$ has $d$ real roots, at least $d - 1$ of the same sign. Equivalently, a full-degree diagonal linear map on the hyperplane of $0$-sum polynomials preserves real-rootedness if and only if its image of $(t-1)^{n-1}(t+n-1)$ has $d$ real roots, at least $d - 1$ of the same sign; we also classify degree-losing maps, where requiring $d - 1$ finite roots fails. The proof is completely computer-free and establishes that, for $n = d$, every interior hook-shaped hyperbolic hypersurface in $\RP^{d-1}$ is smooth away from the zero-sum hyperplane $\{e_1(y) = 0\}$, together with a slice-wise positive semidefinite B\'ezoutian decomposition of the mixed directional derivative $\Delta_{\one,\one} p := (D_{\one} p)^2 - p D_{\one}^2 p$. Finally, we prove that in every degree $d \ge 5$ there exist diagonal $0$-sum hyperbolicity preservers admitting no linear hyperbolicity-preserving extension at all---diagonal or non-diagonal---and we disprove the backward implication of Blekherman, Lindberg, and Shu's companion sum-of-squares conjecture for all $d \ge 3$ and $n \ge 2$.\hspace{0.2em}\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{7.5}{8.8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-07, 16:57 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24945582}{doi:10.5281/zenodo.24945582} (latest \href{https://doi.org/10.5281/zenodo.24945581}{24945581}) $\cdot$ \href{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v1.00}{GitHub v1.00} $\cdot$ \href{https://hexagonmath.org/2612.00707}{Hexagon 2612.00707}
\item \textbf{2026-12-14, 09:01 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.25183760}{doi:10.5281/zenodo.25183760} $\cdot$ \href{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-20, 16:43 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25457322}{doi:10.5281/zenodo.25457322} $\cdot$ \href{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 03:40 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25550742}{doi:10.5281/zenodo.25550742} $\cdot$ \href{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v2.03/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-11-000019} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-11-000019&version=1} registers 4 selected statements, covering Theorems~1.1, 1.3, 1.4, and~1.5, on tag \url{https://github.com/david44hello/paper_blekherman-lindberg-shu-2023-hook-shaped-hyperbolic/tree/v2.03/lean} ). All 12 checked statements (Theorems~1.1--1.5, Lemmas~2.1--2.4 and~3.1, Proposition~3.2, and~Proposition~3.3) are proved unconditionally using only Lean's three standard axioms. The $(d-r)$ dimension assertion for the polynomial subspace in~Proposition~3.2 and~Conjecture~8.1 are not formalized in Lean.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

A homogeneous polynomial $p \in \RR[x_1,\dots,x_n]_d$ is \emph{hyperbolic} with respect to a direction $v \in \RR^n$ if $p(v) \neq 0$ and the univariate polynomial $t \mapsto p(x + t v)$ has only real roots for every $x \in \RR^n$. Introduced by G\aa rding~\cite{Gar1959} in partial differential equations and central to convex optimization, determinantal representations, and combinatorics~\cite{HV2007,KPV2015,Wag2011}, hyperbolic polynomials are notoriously difficult to recognize: Saunderson~\cite{Sau2019} proved that deciding whether a given homogeneous polynomial is hyperbolic in a given direction is NP-hard already in degree~$3$. At the same time, symmetric polynomials that are hyperbolic with respect to the all-ones vector $\one = (1,\dots,1)$ act as universal generators of new hyperbolic polynomials: Bauschke, G\"uler, Lewis, and Sendov~\cite[Theorem~3.1]{BGLS2001} showed that composing any symmetric hyperbolic polynomial with the eigenvalues of an arbitrary hyperbolic polynomial produces another hyperbolic polynomial.

\begin{figure}[p]
\centering
\vspace*{-0.22in}
\begin{tikzpicture}[>=Stealth, font=\small]

\node[font=\bfseries\small] at (0, 8.95) {(a) Hook-shaped hyperbolicity (Conj.~2.1), extendability, and Conj.~2.2 ($n \ge d \ge 1$)};

\begin{scope}[shift={(-4.15, 5.05)}]
  \node[font=\footnotesize\bfseries, fill=OpenGrayLight, draw=OpenGray, text=black!85, rounded corners=2pt, inner sep=3pt] at (0.15, 3.38) {BEFORE (BLS 2023/2025)};

  \fill[OpenGrayLight] (-2.55, -0.50) -- (2.95, 1.70) -- (2.95, 2.75) -- (-2.55, 2.75) -- cycle;
  \fill[PriorGreen] (-2.55, -0.50) -- (-0.06, 0.50) -- (-0.06, 2.75) -- (-2.55, 2.75) -- cycle;
  \fill[OpenGray!22, pattern=north east lines, pattern color=OpenGray!55] (-0.06, 0.50) -- (1.28, 1.03) -- (1.28, 2.75) -- (-0.06, 2.75) -- cycle;

  \draw[->, thick] (-2.75, -0.70) -- (3.10, -0.70) node[right, font=\footnotesize] {$d$};
  \draw[->, thick] (-2.55, -0.85) -- (-2.55, 2.98) node[left, font=\footnotesize] {$n$};
  \draw[thick, black!65] (-2.55, -0.50) -- (2.95, 1.70);
  \node[rotate=22, font=\scriptsize, text=black!75] at (1.55, 0.90) {$n = d$};
  \draw[dashed, thick, DisprovedRed!80] (-0.06, -0.70) -- (-0.06, 2.75);

  \foreach \x/\lab in {-2.25/1, -1.63/2, -1.02/3, -0.40/4, 0.28/5, 0.95/6, 1.62/7, 2.30/8} {
    \draw (\x, -0.70) -- (\x, -0.79) node[below, font=\scriptsize] {\lab};
  }
  \node[font=\scriptsize, align=center, text=ProvedGreen!80!black] at (-1.32, 1.75) {\textbf{Proved}\\($d \le 4$,\\diagonal\\extension)};
  \node[font=\scriptsize, align=center, text=black!85, fill=white, fill opacity=0.88, text opacity=1, inner sep=1.6pt, rounded corners=1.5pt] at (0.61, 1.92) {\textbf{?} Open\\(num.\\SDP)};
  \node[font=\scriptsize, align=center, text=OpenGray] at (2.12, 2.08) {\textbf{?} Open\\($d \ge 7$)};

  \draw[fill=DisprovedRedLight, draw=DisprovedRed!70] (-0.06, -1.56) rectangle (2.95, -1.16);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -1.56) rectangle (-0.06, -1.16);
  \node[font=\scriptsize, text=ProvedGreen!80!black] at (-1.30, -1.36) {Diag.\ ext.};
  \node[font=\fontsize{6.3}{7.2}\selectfont, text=DisprovedRed!90!black] at (1.45, -1.36) {Diag.\ fails; non-diag.\ \textbf{?}};
  \node[anchor=east, font=\scriptsize\bfseries] at (-2.62, -1.36) {Ext.};

  \draw[fill=OpenGrayLight, draw=OpenGray] (-1.32, -1.94) rectangle (2.95, -1.66);
  \draw[fill=OpenGrayLight, draw=OpenGray] (-0.71, -2.22) rectangle (2.95, -1.94);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -1.94) rectangle (-1.32, -1.66);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -2.22) rectangle (-0.71, -1.94);
  \node[font=\fontsize{6.0}{6.8}\selectfont, text=OpenGray!90!black] at (0.82, -1.80) {($\Leftarrow$) Backward: \textbf{? Open} ($d \ge 3$)};
  \node[font=\fontsize{6.0}{6.8}\selectfont, text=OpenGray!90!black] at (1.12, -2.08) {($\Rightarrow$) Forward: \textbf{? Open} ($d \ge 4$)};
  \node[anchor=east, font=\scriptsize\bfseries] at (-2.62, -1.94) {C2.2};
\end{scope}

\draw[->, line width=2.0pt, black!75] (-0.52, 5.65) -- (0.38, 5.65);

\begin{scope}[shift={(3.95, 5.05)}]
  \node[font=\footnotesize\bfseries, fill=ProvedGreen, text=white, rounded corners=2pt, inner sep=3pt] at (0.15, 3.38) {AFTER (This paper)};

  \fill[ProvedGreen!85] (-2.55, -0.50) -- (2.95, 1.70) -- (2.95, 2.75) -- (-2.55, 2.75) -- cycle;
  \fill[PriorGreen] (-2.55, -0.50) -- (-0.06, 0.50) -- (-0.06, 2.75) -- (-2.55, 2.75) -- cycle;

  \draw[->, thick] (-2.75, -0.70) -- (3.10, -0.70) node[right, font=\footnotesize] {$d$};
  \draw[->, thick] (-2.55, -0.85) -- (-2.55, 2.98) node[left, font=\footnotesize] {$n$};
  \draw[thick, black!75] (-2.55, -0.50) -- (2.95, 1.70);
  \node[rotate=22, font=\scriptsize, text=black!80] at (1.55, 0.90) {$n = d$};
  \draw[dashed, thick, white] (-0.06, 0.50) -- (-0.06, 2.75);

  \foreach \x/\lab in {-2.25/1, -1.63/2, -1.02/3, -0.40/4, 0.28/5, 0.95/6, 1.62/7, 2.30/8} {
    \draw (\x, -0.70) -- (\x, -0.79) node[below, font=\scriptsize] {\lab};
  }
  \node[font=\scriptsize, align=center, text=ProvedGreen!80!black] at (-1.32, 1.75) {Prior\\($d \le 4$)};
  \node[font=\scriptsize, align=center, text=white] at (1.45, 2.02) {\textbf{NEW: Proved}\\$\forall\,n \ge d \ge 5$\\(Thm.~1.1)};

  \draw[fill=DisprovedRed, draw=DisprovedRed!80!black, postaction={pattern=north east lines, pattern color=white, opacity=0.22}] (-0.06, -1.56) rectangle (2.95, -1.16);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -1.56) rectangle (-0.06, -1.16);
  \node[font=\scriptsize, text=ProvedGreen!80!black] at (-1.30, -1.36) {Diag.\ ext.};
  \node[font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=white] at (1.45, -1.36) {No linear ext.\ (1.4)};
  \node[anchor=east, font=\scriptsize\bfseries] at (-2.62, -1.36) {Ext.};

  \draw[fill=DisprovedRed, draw=DisprovedRed!80!black, postaction={pattern=north east lines, pattern color=white, opacity=0.22}] (-1.32, -1.94) rectangle (2.95, -1.66);
  \draw[fill=OpenGrayLight, draw=OpenGray] (-0.71, -2.22) rectangle (2.95, -1.94);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -1.94) rectangle (-1.32, -1.66);
  \draw[fill=PriorGreen, draw=ProvedGreen!70] (-2.55, -2.22) rectangle (-0.71, -1.94);
  \node[font=\fontsize{6.0}{6.8}\selectfont\bfseries, text=white] at (0.82, -1.80) {($\Leftarrow$) Disproved $\forall\,d \ge 3$ (1.5)};
  \node[font=\fontsize{6.0}{6.8}\selectfont, text=OpenGray!90!black] at (1.12, -2.08) {($\Rightarrow$) Forward: \textbf{? Open} ($d \ge 4$)};
  \node[anchor=east, font=\scriptsize\bfseries] at (-2.62, -1.94) {C2.2};
\end{scope}

\node[font=\bfseries\small] at (0, 2.15) {(b) Exact quintic root-simplex face $\Delta_5 = \{(r_1, r_2, w, w) : r_1 \ge r_2 \ge w \ge 0,\; r_1 + r_2 + 2w = 1\}$};

\begin{scope}[shift={(-7.20, -3.15)}]
  \begin{axis}[
    width=6.9cm, height=5.3cm,
    xmin=0.10, xmax=1.06, ymin=-0.02, ymax=0.285,
    xlabel={$r_1$}, ylabel={$w$},
    xlabel style={font=\footnotesize, yshift=3pt},
    ylabel style={font=\footnotesize, yshift=-6pt},
    tick label style={font=\scriptsize},
    title={BEFORE ($65.9\%$ non-extendable, open)},
    title style={font=\footnotesize\bfseries, yshift=-3pt},
    axis lines=left,
    xtick={0.25,0.5,0.75,1.0},
    ytick={0,0.1,0.2,0.25},
    clip=false
  ]
    \addplot[fill=OpenGrayLight, draw=none] coordinates {
      (0.5000,0.0000) (1.0000,0.0000) (0.9516,0.0083) (0.9062,0.0167) (0.8636,0.0250) (0.8235,0.0333)
      (0.7857,0.0417) (0.7500,0.0500) (0.7162,0.0583) (0.6842,0.0667) (0.6538,0.0750) (0.6250,0.0833)
      (0.5976,0.0917) (0.5714,0.1000) (0.5465,0.1083) (0.5227,0.1167) (0.5000,0.1250) (0.4783,0.1333)
      (0.4574,0.1417) (0.4375,0.1500) (0.4184,0.1583) (0.4000,0.1667) (0.3824,0.1750) (0.3654,0.1833)
      (0.3491,0.1917) (0.3333,0.2000) (0.3182,0.2083) (0.3036,0.2167) (0.2895,0.2250) (0.2759,0.2333)
      (0.2627,0.2417) (0.2500,0.2500)
    } -- cycle;
    \addplot[fill=PriorGreen, draw=none] coordinates {
      (1.0000,0.0000) (0.9516,0.0083) (0.9062,0.0167) (0.8636,0.0250) (0.8235,0.0333)
      (0.7857,0.0417) (0.7500,0.0500) (0.7162,0.0583) (0.6842,0.0667) (0.6538,0.0750) (0.6250,0.0833)
      (0.5976,0.0917) (0.5714,0.1000) (0.5465,0.1083) (0.5227,0.1167) (0.5000,0.1250) (0.4783,0.1333)
      (0.4574,0.1417) (0.4375,0.1500) (0.4184,0.1583) (0.4000,0.1667) (0.3824,0.1750) (0.3654,0.1833)
      (0.3491,0.1917) (0.3333,0.2000) (0.3182,0.2083) (0.3036,0.2167) (0.2895,0.2250) (0.2759,0.2333)
      (0.2627,0.2417) (0.2500,0.2500) (1.0000,0.0000)
    } -- cycle;
    \addplot[thick, black!75] coordinates {(0.5,0) (1.0,0) (0.25,0.25) (0.5,0)};
    \addplot[thick, dashed, DisprovedRed!85] coordinates {
      (1.0000,0.0000) (0.9062,0.0167) (0.8235,0.0333) (0.7500,0.0500) (0.6842,0.0667) (0.6250,0.0833)
      (0.5714,0.1000) (0.5227,0.1167) (0.4783,0.1333) (0.4375,0.1500) (0.4000,0.1667) (0.3654,0.1833)
      (0.3333,0.2000) (0.3036,0.2167) (0.2759,0.2333) (0.2500,0.2500)
    };
    \addplot[only marks, mark=*, mark size=2.3pt, mark options={fill=PriorGreen, draw=black, thick}] coordinates {(0.3333, 0.1667)};
    \node[font=\scriptsize, anchor=west, text=black!85] at (axis cs:0.125, 0.055) {$g_5$ (SDP)};
    \draw[->, thin, black!70] (axis cs:0.26, 0.078) -- (axis cs:0.326, 0.160);
    \node[font=\scriptsize, align=center, text=OpenGray!90!black] at (axis cs:0.57, 0.048) {\textbf{? Open}\\non-ext.};
    \node[font=\scriptsize, align=center, text=ProvedGreen!80!black] at (axis cs:0.74, 0.185) {Extendable\\(prior)};
    \draw[->, thin, ProvedGreen!80!black] (axis cs:0.66, 0.165) -- (axis cs:0.54, 0.135);
  \end{axis}
\end{scope}

\draw[->, line width=2.0pt, black!75] (-0.52, -0.75) -- (0.38, -0.75);

\begin{scope}[shift={(0.95, -3.15)}]
  \begin{axis}[
    width=6.9cm, height=5.3cm,
    xmin=0.10, xmax=1.06, ymin=-0.02, ymax=0.285,
    xlabel={$r_1$}, ylabel={$w$},
    xlabel style={font=\footnotesize, yshift=3pt},
    ylabel style={font=\footnotesize, yshift=-6pt},
    tick label style={font=\scriptsize},
    title={AFTER (100\% proved hyperbolic, Thm.~1.1)},
    title style={font=\footnotesize\bfseries, text=ProvedGreen!85!black, yshift=-3pt},
    axis lines=left,
    xtick={0.25,0.5,0.75,1.0},
    ytick={0,0.1,0.2,0.25},
    clip=false
  ]
    \addplot[fill=ProvedGreen!85, draw=none] coordinates {
      (0.5000,0.0000) (1.0000,0.0000) (0.9516,0.0083) (0.9062,0.0167) (0.8636,0.0250) (0.8235,0.0333)
      (0.7857,0.0417) (0.7500,0.0500) (0.7162,0.0583) (0.6842,0.0667) (0.6538,0.0750) (0.6250,0.0833)
      (0.5976,0.0917) (0.5714,0.1000) (0.5465,0.1083) (0.5227,0.1167) (0.5000,0.1250) (0.4783,0.1333)
      (0.4574,0.1417) (0.4375,0.1500) (0.4184,0.1583) (0.4000,0.1667) (0.3824,0.1750) (0.3654,0.1833)
      (0.3491,0.1917) (0.3333,0.2000) (0.3182,0.2083) (0.3036,0.2167) (0.2895,0.2250) (0.2759,0.2333)
      (0.2627,0.2417) (0.2500,0.2500)
    } -- cycle;
    \addplot[fill=PriorGreen, draw=none] coordinates {
      (1.0000,0.0000) (0.9516,0.0083) (0.9062,0.0167) (0.8636,0.0250) (0.8235,0.0333)
      (0.7857,0.0417) (0.7500,0.0500) (0.7162,0.0583) (0.6842,0.0667) (0.6538,0.0750) (0.6250,0.0833)
      (0.5976,0.0917) (0.5714,0.1000) (0.5465,0.1083) (0.5227,0.1167) (0.5000,0.1250) (0.4783,0.1333)
      (0.4574,0.1417) (0.4375,0.1500) (0.4184,0.1583) (0.4000,0.1667) (0.3824,0.1750) (0.3654,0.1833)
      (0.3491,0.1917) (0.3333,0.2000) (0.3182,0.2083) (0.3036,0.2167) (0.2895,0.2250) (0.2759,0.2333)
      (0.2627,0.2417) (0.2500,0.2500) (1.0000,0.0000)
    } -- cycle;
    \addplot[thick, black!80] coordinates {(0.5,0) (1.0,0) (0.25,0.25) (0.5,0)};
    \addplot[thick, dashed, white] coordinates {
      (1.0000,0.0000) (0.9062,0.0167) (0.8235,0.0333) (0.7500,0.0500) (0.6842,0.0667) (0.6250,0.0833)
      (0.5714,0.1000) (0.5227,0.1167) (0.4783,0.1333) (0.4375,0.1500) (0.4000,0.1667) (0.3654,0.1833)
      (0.3333,0.2000) (0.3036,0.2167) (0.2759,0.2333) (0.2500,0.2500)
    };
    \addplot[only marks, mark=*, mark size=2.4pt, color=DisprovedRed] coordinates {(0.3333, 0.1667)};
    \node[font=\scriptsize\bfseries, align=center, anchor=west, text=DisprovedRed!90!black] at (axis cs:0.112, 0.052) {$g_5$\\(Thm.~1.4)};
    \draw[->, thin, DisprovedRed!85!black] (axis cs:0.245, 0.095) -- (axis cs:0.325, 0.160);
    \node[font=\scriptsize\bfseries, align=center, text=white] at (axis cs:0.59, 0.045) {NEW\\proved};
    \node[font=\scriptsize, align=center, text=black!85] at (axis cs:0.78, 0.200) {$r_1 = \frac{1-2w}{1+4w}$};
    \draw[->, thin, black!75] (axis cs:0.67, 0.183) -- (axis cs:0.50, 0.128);
  \end{axis}
\end{scope}

\node[draw=black!25, rounded corners=2pt, inner sep=4pt, font=\scriptsize, anchor=north] at (0, -4.10) {%
  \tikz\draw[sharp corners, fill=PriorGreen, draw=ProvedGreen!70] (0,0) rectangle (0.28,0.18);\; Prior proved ($d \le 4$ / extendable)\quad
  \tikz\draw[sharp corners, fill=ProvedGreen!85, draw=ProvedGreen!60!black] (0,0) rectangle (0.28,0.18);\; \textbf{NEW} proved\quad
  \tikz\draw[sharp corners, fill=DisprovedRed, draw=DisprovedRed!80!black, postaction={pattern=north east lines, pattern color=white, opacity=0.25}] (0,0) rectangle (0.28,0.18);\; \textbf{NEW} disproved / obstructed\quad
  \tikz\draw[sharp corners, fill=OpenGrayLight, draw=OpenGray] (0,0) rectangle (0.28,0.18);\; Open (\textbf{?})
};
\end{tikzpicture}
\caption{Before-and-after mathematical landscape of Blekherman--Lindberg--Shu Conjectures~2.1 and~2.2.
\textbf{(a)}~Across the full wedge $n \ge d \ge 1$, Conjecture~2.1 was previously proved only for $d \le 4$ via diagonal P\'olya--Schur extendability (pale green) and open for all $d \ge 5$ (with only numerical SDP samples for $d = 5, 6$). Theorem~\ref{thm:main} resolves Conjecture~2.1 across all $n \ge d \ge 1$ without computer assistance (bold green), Theorem~\ref{thm:nonext} rules out even non-diagonal linear extensions on $\RR[t]_d$ for all $d \ge 5$ (hatched red), and Theorem~\ref{thm:conj22} disproves the backward implication of Conjecture~2.2 for all $d \ge 3$ and $n \ge 2$ (hatched red), while the forward implication of Conjecture~2.2 remains open for $d \ge 4$ (gray; it holds for $d \le 3$).
\textbf{(b)}~The exact $2$-dimensional quintic root-simplex face $\Delta_5 = \{(r_1, r_2, w, w) : r_1 \ge r_2 \ge w \ge 0,\; r_1 + r_2 + 2w = 1\}$ of the normalized positive-root simplex: for $w > 0$, diagonal extendability holds precisely for $r_1 \ge (1 - 2w)/(1 + 4w)$ (Remark~\ref{rem:quintic-face}; the $w = 0$ edge reduces to $d = 3$ and is diagonally extendable), leaving $6\ln 2 - \frac{7}{2} \approx 65.9\%$ of $\Delta_5$ non-extendable (containing the isolated SDP-verified quintic $g_5$ at $(\frac{1}{3}, \frac{1}{6})$). Theorem~\ref{thm:main} proves hyperbolicity throughout the entire face.}
\label{fig:before-after}
\end{figure}

Motivated by this structural role and by the P\'olya--Schur~\cite{PS1914} and Borcea--Br\"and\'en~\cite{BB2009a,BB2009b} classifications of hyperbolicity preservers, Blekherman, Lindberg, and Shu~\cite{BLS2025,Shu2023} (first posed in the \emph{Oberwolfach Reports} of March~2023 and published in \emph{J.\ Pure Appl.\ Algebra} in~2025) introduced the subspace $\GG_{n,d} \subset \RR[x_1,\dots,x_n]_d$ of \emph{hook-shaped} symmetric polynomials
\[
p(x) \;=\; \sum_{i=1}^{\min(n,d)} a_i \, \te_1^{\,n}(x)^{d-i}\,\te_i^{\,n}(x),
\qquad \te_k^{\,n}(x) := \binom{n}{k}^{-1} e_k(x),
\]
where $e_k(x)$ is the $k$-th elementary symmetric polynomial. They established a linear bijection~\cite[Theorem~1.6]{BLS2025} between $\GG_{n,d}$ and diagonal linear operators $T : \RR[t]_{n,0} \to \RR[t]_{d,0}$ on the hyperplane $\RR[t]_{m,0} := \{f \in \RR[t]_m : [t^{m-1}]f = 0\}$ of $0$-sum polynomials (whose roots sum to zero): $p \in \GG_{n,d}$ with $p(\one) \neq 0$ is symmetric hyperbolic if and only if $T$ maps the real-rooted subset $\HH_{n,0} \subset \RR[t]_{n,0}$ into $\HH_{d,0}$. In~\cite[Conjecture~1]{Shu2023} and~\cite[Conjecture~2.1]{BLS2025}, they conjectured that a single test polynomial decides this property for all $n \ge d \ge 1$.

\subsection{Main results}

In this paper, we completely resolve Blekherman--Lindberg--Shu Conjecture~2.1 for all hook-shaped symmetric hyperbolic polynomials and all full-degree diagonal $0$-sum hyperbolicity preservers in every degree $d \ge 1$ and every $n \ge d$, together with the exact classification for degree-losing maps. Unlike the prior $d \le 4$ proof of~\cite{BLS2025}, which relied on extending every $0$-sum preserver to a full diagonal P\'olya--Schur preserver on $\RR[t]_n$---an approach that fails in every degree $d \ge 5$---our proof is completely computer-free and works directly on the zero-sum hyperplane via root-cone homotopy, universal apolarity, $\RP^1$ M\"obius--Rolle elimination, and a Krawtchouk--Euler factorization on $2$-block partitions. Table~\ref{tab:before-after} and Figure~\ref{fig:before-after} summarize our results against the prior state of the literature.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}p{3.6cm}p{5.5cm}p{6.0cm}@{}}
\toprule
\textbf{Question} & \textbf{Before (BLS 2023/2025~\cite{BLS2025,Shu2023})} & \textbf{After (This paper)} \\
\midrule
Hook-shaped symmetric hyperbolicity / Conj.~2.1 ($\gamma_0 \neq 0$) &
Proved for $d \le 4$ via diagonal extension; numerical SOS checks for $d = 5, 6$; open for all $d \ge 5$. &
\textbf{Proved in full} for all $n \ge d \ge 1$, $100\%$ computer-free (Theorem~\ref{thm:main}(1)). \\
\addlinespace[4pt]
Degree-losing diagonal maps ($\gamma_0 = 0$) &
Implicitly omitted in literal statement (necessity fails for e.g.\ $T(f)=f(0)$ at $n=d=3$). &
\textbf{Exact classification:} all finite roots of $g$ real and on one closed half-line (Theorem~\ref{thm:main}(2)). \\
\addlinespace[4pt]
Real projective smoothness \& B\'ezoutian &
Not addressed in~\cite{BLS2025,Shu2023}. &
\textbf{Smooth away from $\{e_1 = 0\}$} for all interior $g$ ($n = d$), exact $0$-multiplicity, and slice-wise PSD B\'ezoutian $B(P',-Q) \succeq 0$ (Theorem~\ref{thm:smoothness}). \\
\addlinespace[4pt]
Extendability to full $\RR[t]_d$ ($d \ge 5$) &
Diagonal extendability fails for $d \ge 5$ (via Julia SDP on a quintic); non-diagonal extensions open. &
\textbf{No linear extension at all} (diagonal or non-diagonal) for all $d \ge 5$, computer-free (Theorem~\ref{thm:nonext}). \\
\addlinespace[4pt]
Companion Conj.~2.2 ($\Delta_{\one,\one} p$ SOS $\iff$ hyperbolic) &
Stated for all $p \in \GG_{n,d}$ (elementary for $d \le 2$ or $n = 1$; forward holds for $d = 3$); numerical SOS checks for $d \le 6$. &
\textbf{Backward ($\Leftarrow$) disproved} for all $d \ge 3, n \ge 2$ via explicit rational SOS (Theorem~\ref{thm:conj22}); forward ($\Rightarrow$, $d \ge 4$) and weak SOS-hyperbolicity (Conj.~2.3) remain open. \\
\bottomrule
\end{tabular}
\caption{Before-and-after comparison of the prior results of Blekherman, Lindberg, and Shu~\cite{BLS2025,Shu2023} against the theorems proved in this paper.}
\label{tab:before-after}
\end{table}

We denote by $\HH_{m,0} \subset \RR[t]_{m,0}$ the set of $0$-sum univariate polynomials having only real roots (including the zero polynomial and lower-degree real-rooted polynomials in $\RR[t]_{m-2} \subset \RR[t]_{m,0}$). A linear map $T : \RR[t]_{n,0} \to \RR[t]_{d,0}$ is \emph{diagonal} if there exist scalars $\gamma_0, \gamma_2, \dots, \gamma_d \in \RR$ such that $T(t^{n-k}) = \gamma_k t^{d-k}$ for $k \in \{0, 2, \dots, d\}$ and $T(t^{n-k}) = 0$ for $k > d$; it is a \emph{$0$-sum hyperbolicity preserver} if $T(\HH_{n,0}) \subseteq \HH_{d,0}$.

\begin{theorem}[Resolution of Blekherman--Lindberg--Shu Conjecture~2.1 and degree-loss classification]\label{thm:main}
Let $n \ge d \ge 1$, let $T : \RR[t]_{n,0} \to \RR[t]_{d,0}$ be a diagonal linear map with $T(t^{n-k}) = \gamma_k t^{d-k}$, and set $g(t) := T\bigl((t - 1)^{n-1}(t + n - 1)\bigr)$.
\begin{enumerate}
\item \emph{(Full-degree symbols and hook-shaped symmetric polynomials, $\gamma_0 \neq 0$).}
If $\gamma_0 \neq 0$ (equivalently $\deg g = d$), then $T$ is a $0$-sum hyperbolicity preserver if and only if $g$ has $d$ real roots with at least $d - 1$ lying on one closed half-line (all $\ge 0$ or all $\le 0$). Equivalently, a hook-shaped symmetric polynomial $p \in \GG_{n,d}$ with $p(\one) \neq 0$ is hyperbolic with respect to $\one$ if and only if $q(t - \tfrac{1}{n})$ has $d$ real roots with at least $d - 1$ of the same sign, where $q(t) := p(\mathbf{e}_1 + t\one)$ and $\mathbf{e}_1 = (1,0,\dots,0) \in \RR^n$.
\item \emph{(Degree-losing symbols, $\gamma_0 = 0$).}
If $\gamma_0 = 0$ (equivalently $\deg g \le d - 2$), then $T$ is a $0$-sum hyperbolicity preserver if and only if all finite roots of $g$ are real and lie on one closed half-line (all $\ge 0$ or all $\le 0$, counting $0$ on either closed half-line, and including $g \equiv 0$).
\end{enumerate}
\end{theorem}

As Theorem~\ref{thm:main}(2) records, literal necessity of ``$d - 1$ finite roots of the same sign'' fails for unrestricted degree-losing maps: for $n = d = 3$, the diagonal map $T(f) = f(0)$ preserves $\HH_{3,0}$ yet sends $(t-1)^2(t+2)$ to the constant~$2$, which has zero finite roots. Nor can the degree-losing condition be glossed as ``counting roots at infinity on one half-line'': for $n = d = 4$, the diagonal map $T(t^4) = T(t) = 0$, $T(t^2) = -t^2$, $T(1) = 2$ sends $(t-1)^3(t+3)$ to $6(t-1)(t+1)$ (two roots at infinity and one at $+1$), yet $T\bigl((t^2-1)^2\bigr) = 2t^2 + 2$ is not real-rooted. On the other hand, for hook-shaped symmetric polynomials $p \in \GG_{n,d}$, the condition $p(\one) \neq 0$ (equivalently $\gamma_0 \neq 0$) is built into the definition of hyperbolicity with respect to $\one$, so Theorem~\ref{thm:main}(1) characterizes \emph{all} hook-shaped symmetric hyperbolic polynomials without exception.

Let $\HH_{+,0,d} \subset \HH_{d,0}$ be the set of monic degree-$d$ polynomials $g$ with $d - 1$ nonnegative roots $r_1 \ge \dots \ge r_{d-1} \ge 0$ and one nonpositive root $-S := -\sum_{i=1}^{d-1} r_i$, and let $\inte(\HH_{+,0,d})$ be the subset with strictly distinct nonzero roots $r_1 > \dots > r_{d-1} > 0 > -S$. For each $g \in \RR[t]_{d,0}$ with leading coefficient~$1$, let $T_g : \RR[t]_{n,0} \to \RR[t]_{d,0}$ be the unique diagonal map sending $g_0^+(t) := (t - (n-1))(t+1)^{n-1}$ to $g(t)$, and let $p_g \in \GG_{n,d}$ be the corresponding normalized hook-shaped polynomial satisfying $p_g(\one) = 1$; for $n = d$ and $x \in H_0 := \{x \in \RR^d : \sum_{j=1}^d x_j = 0\}$, it satisfies $T_g(h_x)(t) = (-1)^d p_g(x - t\one)$, where $h_x(t) := \prod_{j=1}^d (t - x_j)$.

The heart of our proof is an unconditional exact root-location theorem on every $2$-block partition $h_{a,b}(t) := (t+b)^a(t-a)^b$ ($a, b \ge 1$, $a + b = d$), proved via a Krawtchouk orthogonal polynomial symbol and an Euler differential factorization.

\begin{theorem}[$2$-Block Krawtchouk--Descartes--Euler--Rolle Theorem]\label{thm:twoblock}
Let $d \ge 2$, let $a, b \ge 1$ be integers with $a + b = d$, and let $g \in \inte(\HH_{+,0,d})$ have roots $r_1 > r_2 > \dots > r_{d-1} > 0 > -S$. Then
\[
P_{a,b}(t) \;:=\; T_g\bigl((t+b)^a(t-a)^b\bigr)(t)
\]
has exact degree~$d$, exactly $a$ strictly distinct positive roots (lying strictly in $(b r_{d-1}, b r_1)$ when $b \ge 2$, and equal to $r_{d-1} < \dots < r_1$ when $b = 1$), and exactly $b$ strictly distinct negative roots (lying strictly in $(-a r_1, -a r_{d-1})$ when $a \ge 2$, and equal to $-r_1 < \dots < -r_{d-1}$ when $a = 1$). In particular, $P_{a,b}(t)$ has $d$ strictly distinct nonzero real roots.
\end{theorem}

The singularity-obstruction machinery proving Theorem~\ref{thm:main} simultaneously yields sharp geometric smoothness of the projective hyperbolic hypersurface $\{p_g(y) = 0\} \subset \RP^{d-1}$ and an exact positive semidefinite B\'ezoutian decomposition of the mixed derivative $\Delta_{\one,\one} p_g := (D_{\one} p_g)^2 - p_g D_{\one}^2 p_g$. Let $D(f)(t) := d f(t) - t f'(t)$ denote the polar derivative at~$0$ and let $\star_m$ denote degree-$m$ Schur--Szeg\H{o} composition (Section~\ref{sec:prelim}).

\begin{theorem}[Root simplicity, real projective smoothness, and exact B\'ezoutian]\label{thm:smoothness}
Let $d \ge 2$, let $g \in \inte(\HH_{+,0,d})$, and let $x \in H_0 \setminus \{0\}$ (allowing arbitrary repeated coordinates). Set $P(t) := T_g(h_x)(t)$ and $Q(t) := D(P)(t) = d P(t) - t P'(t)$.
\begin{enumerate}
\item Every nonzero root of $P(t)$ is strictly simple. Equivalently, the real projective hypersurface $\{p_g(y) = 0\} \subset \RP^{d-1}$ is smooth at every real point $[y] \in \RP^{d-1}$ with $e_1(y) \neq 0$.
\item The multiplicity of $0$ as a root of $P(t)$ equals its exact multiplicity as a root of $h_x(t)$.
\item If $x$ has pairwise distinct coordinates, then $P'(t) = d\, T_{g'/d}(h_x'/d)(t)$ and $Q(t) = -\frac{1}{d(d-1)}(D(g) \star_{d-2} D(h_x))(t)$ both have strictly distinct real roots, and $Q$ strictly interlaces $P'$.
\item The symmetric $(d-1)\times(d-1)$ B\'ezoutian $B(P', -Q)(s,t) := \frac{P'(s)(-Q(t)) - P'(t)(-Q(s))}{s-t}$ satisfies
\[
B(P', -Q)(s,t) \;=\; d\, H(P)(s,t) - P'(s) P'(t) \;\succeq\; 0,
\qquad H(P)(s,t) := \frac{P(s)P'(t) - P'(s)P(t)}{s-t},
\]
and on the diagonal $s = t$ gives
\[
\Delta_{\one,\one} p_g(x - t\one) \;=\; \frac{1}{d}\, B(P', -Q)(t,t) + \frac{1}{d}\bigl(P'(t)\bigr)^2 \;\ge\; 0.
\]
\end{enumerate}
\end{theorem}

Blekherman, Lindberg, and Shu~\cite[Theorem~1.8 and Lemma~5.7]{BLS2025} proved that diagonal extendability of $0$-sum hyperbolicity preservers fails in every degree $d \ge 5$, using a Julia sum-of-squares computation for the quintic associated to $g_5(t) = (t+6)(t-1)^2(t-2)^2$. We show without computer assistance that this obstruction is genuinely intrinsic: no linear hyperbolicity-preserving extension exists at all, even dropping diagonality (outside the full Borcea--Br\"and\'en theory on $\RR[t]_d$).

\begin{theorem}[Non-diagonal non-extendability for all $d \ge 5$]\label{thm:nonext}
For every $d \ge 5$, let $g_d(t) := t^{d-5}(t+6)(t-1)^2(t-2)^2 \in \HH_{+,0,d}$. Then $T_{g_d} : \RR[t]_{d,0} \to \RR[t]_{d,0}$ is a $0$-sum hyperbolicity preserver, yet there exists no linear hyperbolicity preserver $\widetilde{T} : \RR[t]_d \to \RR[t]_d$ (diagonal or non-diagonal) whose restriction to $\RR[t]_{d,0}$ equals $T_{g_d}$.
\end{theorem}

Finally, companion Conjecture~2.2 of~\cite{BLS2025} (see also~\cite[Conjecture~2]{Shu2023}) asks whether $p \in \GG_{n,d}$ is symmetric hyperbolic if and only if $\Delta_{\one,\one} p$ is a sum of squares (SOS). While the forward implication remains open for general $d \ge 4$, a five-line explicit family refutes the backward implication in every degree $d \ge 3$ and every $n \ge 2$.

\begin{theorem}[Disproof of the backward implication of Conjecture~2.2]\label{thm:conj22}
For every $d \ge 3$ and every $n \ge 2$, the hook-shaped polynomial
\[
p_{n,d}(x) \;:=\; 2\,\te_1^{\,n}(x)^d - \te_1^{\,n}(x)^{d-2}\te_2^{\,n}(x) \;\in\; \GG_{n,d}
\]
satisfies $p_{n,d}(\one) = 1 \neq 0$ and is not hyperbolic with respect to $\one$, yet $\Delta_{\one,\one} p_{n,d}(x)$ is an explicit rational sum of squares.
\end{theorem}

\subsection{Overview of the proof}

After reducing $n \ge d$ to $n = d$ via Rolle collapse (Lemma~\ref{lem:rolle}), we connect an explicit extendable basepoint $g_0^{\mathrm{ext}} = \delta_d\bigl(\prod_{j=1}^d(t-j)\bigr)$ to any target $g_1 \in \inte(\HH_{+,0,d})$ by a straight-line homotopy $g_s$ inside the open convex root cone $\{r_1 > \dots > r_{d-1} > 0\}$. If hyperbolicity first failed at $s_* < 1$, Hurwitz's theorem would produce a multiple real root $\xi^*$ of $P_* = T_{g_*}(h_{x^*})$ for some $x^* \in \mathbb{S}^{d-1} \cap H_0$ at a boundary point $g_*$ that is still hyperbolic. When $\xi^* \neq 0$, vanishing of $\nabla p_{g_*}(x^* - \xi^*\one)$ forces the apolarity polynomial $M_{\xi^*}(c) = \prod_{\ell=1}^{d-2}(\xi^* + \nu_\ell c)$ into a structured subspace $\widehat{V_K^\perp}$ (Proposition~\ref{prop:apolarity}); a downward $\RP^1$ M\"obius--Rolle induction eliminates every root-multiplicity partition of $d$ except $2$-block partitions $h_{a,b}$ (Proposition~\ref{prop:rp1-rolle}), which are ruled out unconditionally by Theorem~\ref{thm:twoblock}. When $\xi^* = 0$, rescaling by the minimal modulus of a sequence of non-real roots produces a nonzero limiting polynomial $L(w)$ which, after ruling out trivial degrees $M \le 1$ and monomials, is a Schur--Szeg\H{o} composition $-\frac{M!}{d!}(G_a \star_M q_\infty)(w)$ with a multiple nonzero real root on $\mathbb{S}^1$, contradicting strict root simplicity of Schur--Szeg\H{o} compositions (Lemma~\ref{lem:szego-simple}).

\section{Preliminaries, sign conventions, and elementary lemmas}\label{sec:prelim}

\subsection{Spaces, operators, and exact sign conventions}

For $m \ge 1$, let $\RR[t]_m$ be the vector space of real univariate polynomials of degree at most~$m$, let $\RR[t]_{m,0} := \{f \in \RR[t]_m : [t^{m-1}]f = 0\}$, and let $\HH_{m,0} \subset \RR[t]_{m,0}$ be the subset of polynomials having only real roots (including the zero polynomial and lower-degree real-rooted polynomials in $\RR[t]_{m-2} \subset \RR[t]_{m,0}$). Let $H_0 := \{x \in \RR^d : \sum_{j=1}^d x_j = 0\}$. For $x \in \RR^n$, let $\te_k^{\,n}(x) := \binom{n}{k}^{-1} e_k(x)$ for $0 \le k \le n$ ($\te_0^{\,n} = 1$, and $\te_k^{\,n} \equiv 0$ for $k > n$). For $x \in \RR^d$, set $h_x(t) := \prod_{j=1}^d (t - x_j) = \sum_{k=0}^d \binom{d}{k}\tilde{b}_k t^{d-k}$, where $\tilde{b}_k = (-1)^k \te_k^{\,d}(x)$.

For $m \ge 1$, define the coefficient-reversal operator $R_m(f)(u) := u^m f(1/u)$ (also written $f^\#(u) := R_m(f)(u)$ when $m$ is clear), the polar derivative at~$0$,
\[
D_m(f)(t) \;:=\; R_{m-1}\!\left(\frac{d}{du} R_m(f)(u)\right)(t) \;=\; m f(t) - t f'(t),
\]
and the diagonal map $\delta_m(f) := f - D_m(f)$, which acts by $t^{m-k} \mapsto (1 - k) t^{m-k}$ ($0 \le k \le m$). When $m = d$ is clear we abbreviate $D := D_d$.

For two polynomials $f(t) = \sum_{k=0}^m \binom{m}{k}\alpha_k t^{m-k}$ and $h(t) = \sum_{k=0}^m \binom{m}{k}\beta_k t^{m-k}$ in $\RR[t]_m$, their degree-$m$ \emph{Schur--Szeg\H{o} composition} is
\[
(f \star_m h)(t) \;:=\; \sum_{k=0}^m \binom{m}{k}\alpha_k \beta_k\, t^{m-k}.
\]
We will use \emph{Szeg\H{o}'s Composition Theorem}~\cite{Sze1922} (see also~\cite{BB2009a}): if $f, h \in \RR[t]_m$ are real-rooted and all roots of $f$ have the same sign (all $\ge 0$ or all $\le 0$), then $f \star_m h$ is real-rooted.

Define the two opposite reference polynomials in $\HH_{n,0}$:
\begin{align*}
g_0^+(t) &\;:=\; \bigl(t - (n - 1)\bigr)(t + 1)^{n-1} \;=\; \sum_{k=0}^n (1 - k)\binom{n}{k} t^{n-k} \;=\; \delta_n\!\bigl((t + 1)^n\bigr), \\
g_0^-(t) &\;:=\; \bigl(t + (n - 1)\bigr)(t - 1)^{n-1} \;=\; (-1)^n g_0^+(-t) \;=\; \sum_{k=0}^n (1 - k)(-1)^k\binom{n}{k} t^{n-k} \;=\; \delta_n\!\bigl((t - 1)^n\bigr).
\end{align*}
For any diagonal map $T : \RR[t]_{n,0} \to \RR[t]_{d,0}$, we have $T(g_0^-)(t) = (-1)^d T(g_0^+)(-t)$, so $T(g_0^-)$ has $d$ real roots with $d - 1$ of the same sign if and only if $T(g_0^+)$ does.\footnote{In~\cite[Section~5.1]{BLS2025}, the binomial expansion printed for $g_0^-(t) = (t+n-1)(t-1)^{n-1}$ omits the factor $(-1)^k$, which is the expansion of $g_0^+(t)$; since $g_0^-(t) = (-1)^n g_0^+(-t)$, the sign condition is identical for both conventions.}

For any $g(t) = \sum_{k=0}^d \binom{d}{k}\tilde{a}_k t^{d-k} \in \RR[t]_{d,0}$ ($\tilde{a}_1 = 0$), the unique diagonal map $T_g : \RR[t]_{n,0} \to \RR[t]_{d,0}$ satisfying $T_g(g_0^+) = g$ acts on $h(t) = \sum_{k=0}^n \binom{n}{k}\tilde{b}_k t^{n-k} \in \RR[t]_{n,0}$ ($\tilde{b}_1 = 0$) bilinearly in $(g, h)$ by
\begin{equation}\label{eq:Tg-formula}
T_g(h)(t) \;=\; \sum_{\substack{0 \le k \le d \\ k \neq 1}} \binom{d}{k}\frac{\tilde{a}_k \tilde{b}_k}{1 - k}\, t^{d-k}.
\end{equation}
By~\cite[Definition~1.5 and Theorem~1.6]{BLS2025}, for $n \ge d$ every $p \in \GG_{n,d}$ corresponds bijectively to a diagonal operator $T_p^{\mathrm{BLS}} : \RR[t]_{n,0} \to \RR[t]_{d,0}$ defined on monic $h_x$ ($x \in \RR^n$, $\te_1^{\,n}(x) = 0$) by $T_p^{\mathrm{BLS}}(h_x)(t) = p(x - t\one)$, and $p$ is symmetric hyperbolic with respect to $\one$ if and only if $p(\one) \neq 0$ and $T_p^{\mathrm{BLS}}$ is a $0$-sum hyperbolicity preserver. Since $T_p^{\mathrm{BLS}}(t^n) = p(-t\one) = (-1)^d p(\one) t^d$, our monic-preserving normalization $T_p := (-1)^d T_p^{\mathrm{BLS}}$ satisfies $T_p(t^n) = p(\one) t^d$ and $T_p(h_x)(t) = (-1)^d p(x - t\one)$. In particular, the unique $p_g \in \GG_{n,d}$ with $T_{p_g} = T_g$ satisfies $p_g(\one) = 1$ and $T_g(h_x)(t) = (-1)^d p_g(x - t\one)$ for every $x \in \RR^n$ with $\te_1^{\,n}(x) = 0$. Reversing the root signs via $g_-(t) := (-1)^d g(-t)$ gives $T_{g_-}(h)(t) = (-1)^d T_g(h)(-t)$, which preserves real-rootedness identically; hence every full-degree ($T(t^n) \neq 0$) diagonal map whose image of $g_0^+$ has $d$ real roots with $d - 1$ of the same sign reduces, up to nonzero scalar multiplication and $t \mapsto -t$, to $T_g$ with $g \in \HH_{+,0,d}$.

\subsection{Four elementary lemmas}

\begin{lemma}[Rolle collapse $n \to d$; cf.~\cite{BLS2025}, Lemma~3.2]\label{lem:rolle}
For every $n \ge d \ge 1$, every $g \in \RR[t]_{d,0}$ ($\tilde{a}_0 = 1$, $\tilde{a}_1 = 0$), and every $h \in \HH_{n,0}$, the normalized $(n-d)$-th derivative $\tilde{h}(t) := \frac{d!}{n!} h^{(n-d)}(t)$ lies in $\HH_{d,0}$ and satisfies $T_g(h) \equiv T_g(\tilde{h})$.
\end{lemma}

\begin{proof}
Writing $h(t) = \sum_{k=0}^n \binom{n}{k}\tilde{b}_k t^{n-k}$, direct differentiation gives
\[
\tilde{h}(t) \;=\; \frac{d!}{n!}\sum_{k=0}^d \binom{n}{k}\frac{(n-k)!}{(d-k)!}\,\tilde{b}_k t^{d-k} \;=\; \sum_{k=0}^d \binom{d}{k}\tilde{b}_k t^{d-k}.
\]
By Rolle's theorem, $\tilde{h} \in \HH_{d,0}$, and its normalized coefficients $\tilde{b}_0,\dots,\tilde{b}_d$ match those of $h$ identically, so~\eqref{eq:Tg-formula} yields $T_g(h) = T_g(\tilde{h})$.
\end{proof}

\begin{lemma}[Degree-$(d-2)$ subspace identity]\label{lem:subspace}
Let $d \ge 2$. For every $g \in \RR[t]_{d,0}$ and every $q \in \RR[t]_{d-2} \subset \RR[t]_{d,0}$,
\begin{equation}\label{eq:subspace}
T_g(q)(t) \;=\; -\frac{1}{d(d-1)}\bigl(D(g) \star_{d-2} q\bigr)(t).
\end{equation}
In particular, $T_g(h)$ is symmetric in $(g, h) \in \RR[t]_{d,0}^2$, and $D(T_g(h)) = -\frac{1}{d(d-1)}\bigl(D(g) \star_{d-2} D(h)\bigr)$.
\end{lemma}

\begin{proof}
Write $q(t) = \sum_{j=0}^{d-2}\binom{d-2}{j} c_j t^{d-2-j}$. Viewed in $\RR[t]_{d,0}$, its normalized coefficients satisfy $\tilde{b}_0 = \tilde{b}_1 = 0$ and $\binom{d}{k}\tilde{b}_k = \binom{d-2}{k-2} c_{k-2}$ for $2 \le k \le d$. Meanwhile, using $(j+2)\binom{d}{j+2} = \frac{d(d-1)}{j+1}\binom{d-2}{j}$,
\begin{equation}\label{eq:Dg-expansion}
D(g)(t) \;=\; d g(t) - t g'(t) \;=\; \sum_{k=2}^d k\binom{d}{k}\tilde{a}_k t^{d-k} \;=\; d(d-1)\sum_{j=0}^{d-2}\binom{d-2}{j}\frac{\tilde{a}_{j+2}}{j+1}\, t^{d-2-j}.
\end{equation}
Substituting into~\eqref{eq:Tg-formula} yields
\begin{align*}
T_g(q)(t) &\;=\; \sum_{k=2}^d \binom{d-2}{k-2} c_{k-2}\frac{\tilde{a}_k}{1 - k}\, t^{d-k} \\
&\;=\; -\sum_{j=0}^{d-2}\binom{d-2}{j} c_j \frac{\tilde{a}_{j+2}}{j+1}\, t^{d-2-j} \;=\; -\frac{1}{d(d-1)}\bigl(D(g) \star_{d-2} q\bigr)(t).
\end{align*}
Finally, $D(T_g(h))(t) = \sum_{k=2}^d k\binom{d}{k}\frac{\tilde{a}_k\tilde{b}_k}{1-k}t^{d-k} = -d(d-1)\sum_{j=0}^{d-2}\binom{d-2}{j}\frac{\tilde{a}_{j+2}}{j+1}\frac{\tilde{b}_{j+2}}{j+1} t^{d-2-j} = -\frac{1}{d(d-1)}(D(g)\star_{d-2} D(h))(t)$.
\end{proof}

\begin{lemma}[Strict interlacing of $D(g)$ and coefficient alternation]\label{lem:Dg-interlace}
Let $d \ge 3$ and $g \in \inte(\HH_{+,0,d})$ with roots $r_1 > r_2 > \dots > r_{d-1} > 0 > -S$ ($S = \sum_{i=1}^{d-1} r_i$). Then:
\begin{enumerate}
\item $D(g)$ has exact degree $d - 2$, negative leading coefficient $d(d-1)\tilde{a}_2 < 0$, and $d - 2$ strictly distinct positive roots $\nu_1 > \dots > \nu_{d-2} > 0$ strictly interlacing $r_1 > \dots > r_{d-1}$:
\[
0 \;<\; r_{d-1} \;<\; \nu_{d-2} \;<\; r_{d-2} \;<\; \dots \;<\; \nu_1 \;<\; r_1.
\]
\item Every normalized coefficient $\tilde{a}_k$ ($2 \le k \le d$) is nonzero with strict sign $(-1)^{k-1}\tilde{a}_k > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The reciprocal $g^\#(u) = u^d g(1/u) = (1 + S u)\prod_{i=1}^{d-1}(1 - r_i u)$ has $d - 1$ distinct positive roots $0 < 1/r_1 < \dots < 1/r_{d-1}$ and $(g^\#)'(0) = d\tilde{a}_1 = 0$. By Rolle's theorem, $(g^\#)'(u) = u R_{d-2}(D(g))(u)$ vanishes at $u = 0$ and once strictly inside each open interval $(1/r_i, 1/r_{i+1})$ ($1 \le i \le d - 2$). Since $\deg((g^\#)') \le d - 1$ and $(g^\#)''(0) = 2\binom{d}{2}\tilde{a}_2 = 2 e_2(r_1,\dots,r_{d-1},-S) = -\sum_{i=1}^{d-1} r_i^2 - S^2 < 0$, the root $u = 0$ of $(g^\#)'$ is simple, and the reciprocals $\nu_i$ of the $d - 2$ positive roots of $(g^\#)'$ are the $d - 2$ strictly distinct positive roots of $D(g)$, strictly interlacing $r_1 > \dots > r_{d-1}$.

(2) Because $g^\#(u) = 1 + 0\cdot u + \sum_{k=2}^d \binom{d}{k}\tilde{a}_k u^k$ has $d - 1$ positive roots, Descartes' Rule of Signs requires at least $d - 1$ sign changes in $(1, \tilde{a}_2, \tilde{a}_3, \dots, \tilde{a}_d)$. Since this sequence has length~$d$, every entry must be nonzero and alternate strictly in sign starting from $+1$: $(-1)^{k-1}\tilde{a}_k > 0$ for all $2 \le k \le d$.
\end{proof}

\begin{lemma}[Strict simplicity of nonzero roots in Schur--Szeg\H{o} compositions]\label{lem:szego-simple}
Let $M \ge 1$, let $A \in \RR[t]_M$ have $M$ strictly distinct positive roots, and let $B \in \RR[t]_M$ be real-rooted of exact degree~$M$ with $B(t) \not\equiv c\, t^M$. Then $(A \star_M B)(t)$ has no multiple nonzero real root.
\end{lemma}

\begin{proof}
We induct on $M$. For $M = 1$, $\deg(A \star_1 B) \le 1$, so no multiple root exists. Assume $M \ge 2$ and suppose for contradiction that $(A \star_M B)(w_*) = (A \star_M B)'(w_*) = 0$ for some $w_* \in \RR \setminus \{0\}$, with multiplicity $m \ge 2$.
\begin{itemize}
\item \emph{Case (a): $B(0) \neq 0$.} Since $A$ has $M$ strictly distinct positive roots, $A_\varepsilon(t) := A(t) + \varepsilon$ still has $M$ strictly distinct positive roots for all sufficiently small $|\varepsilon| > 0$. By Szeg\H{o}'s Composition Theorem, $(A_\varepsilon \star_M B)(t) = (A \star_M B)(t) + \varepsilon B(0)$ is real-rooted for all small $\varepsilon \in \RR$. Writing $(A \star_M B)(w_* + \delta) = c_m \delta^m + O(|\delta|^{m+1})$ ($c_m \neq 0$), choose small $\varepsilon \in \RR \setminus \{0\}$ with $\sgn(\varepsilon B(0)) = \sgn(c_m)$ (if $m$ is even; either sign if $m \ge 3$ is odd). Setting $\delta = |\varepsilon|^{1/m} z$, the rescaled polynomial $|\varepsilon|^{-1}(A_\varepsilon \star_M B)(w_* + |\varepsilon|^{1/m} z)$ converges uniformly on compact subsets of $\CC$ to $c_m z^m + \sgn(\varepsilon) B(0)$, which has a simple non-real root $z_0 \in \CC \setminus \RR$. By Rouch\'e's theorem on a small disk around $z_0$ disjoint from $\RR$, $A_\varepsilon \star_M B$ acquires a non-real root for small $\varepsilon$, contradicting Szeg\H{o}'s theorem.
\item \emph{Case (b): $B(0) = 0$.} Write $B(t) = t \widetilde{B}(t)$ with $\widetilde{B} \in \RR[t]_{M-1}$ real-rooted and $\widetilde{B}(t) \not\equiv c\, t^{M-1}$. Using $\binom{M-1}{k} = \frac{M-k}{M}\binom{M}{k}$, term-by-term comparison gives
\[
\bigl(A \star_M (t \widetilde{B})\bigr)(t) \;=\; t \cdot \left(\frac{A'}{M} \star_{M-1} \widetilde{B}\right)(t).
\]
By Rolle's theorem, $A'/M$ has $M - 1$ strictly distinct positive roots. Since $w_* \neq 0$, $w_*$ is a multiple nonzero real root of $\frac{A'}{M} \star_{M-1} \widetilde{B}$, contradicting the induction hypothesis. \qedhere
\end{itemize}
\end{proof}

\section{Hyperbolic singularity, universal apolarity, and \texorpdfstring{$\RP^1$}{RP1} Rolle elimination}\label{sec:apolarity}

\begin{lemma}[Hyperbolic singularity]\label{lem:hyp-sing}
Let $p \in \RR[y_1,\dots,y_d]_d$ be hyperbolic with respect to $\one$ ($p(\one) \neq 0$). If $y^* \in \RR^d$ is such that $t \mapsto p(y^* + t\one)$ vanishes at $t = 0$ to order $m \ge 2$, then $\nabla p(y^*) = 0$.
\end{lemma}

\begin{proof}
Suppose $D_w p(y^*) \neq 0$ for some $w \in \RR^d$. Since $p(\one) \neq 0$, the polynomial $t \mapsto p(y^* + t\one)$ is not identically zero, so $p(y^* + t\one) = c_m t^m + O(|t|^{m+1})$ with $2 \le m \le d$ and $c_m \neq 0$. Expanding in $(t, \varepsilon)$ yields
\[
p(y^* + \varepsilon w + t\one) \;=\; c_m t^m + \varepsilon D_w p(y^*) + O\bigl(|t|^{m+1} + |\varepsilon||t| + \varepsilon^2\bigr).
\]
Choose small $\varepsilon \in \RR \setminus \{0\}$ with $\sgn(\varepsilon D_w p(y^*)) = \sgn(c_m)$ (for even $m$; either sign for odd $m \ge 3$). Setting $t = |\varepsilon|^{1/m} z$, the rescaled polynomial $|\varepsilon|^{-1} p(y^* + \varepsilon w + |\varepsilon|^{1/m} z \one)$ converges uniformly on compacta of $\CC$ to $c_m z^m + \sgn(\varepsilon) D_w p(y^*)$, which has a simple non-real root $z_0 \in \CC \setminus \RR$. By Rouch\'e's theorem on a small disk around $z_0$ disjoint from $\RR$, $t \mapsto p(y^* + \varepsilon w + t\one)$ has a non-real root for small $\varepsilon$, contradicting hyperbolicity of $p$.
\end{proof}

\begin{proposition}[Universal apolarity obstruction at nonzero singular points]\label{prop:apolarity}
Let $d \ge 3$ and $g \in \inte(\HH_{+,0,d})$ be such that $p_g \in \GG_{d,d}$ is hyperbolic with respect to $\one$. Suppose $x \in H_0 \setminus \{0\}$ and $\xi \in \RR \setminus \{0\}$ satisfy $P(\xi) = P'(\xi) = 0$, where $P(t) := T_g(h_x)(t)$. Factor $h_x$ into its $r \ge 2$ distinct real roots $u_1 < \dots < u_r$ as $h_x(t) = \prod_{\alpha=1}^r (t - u_\alpha)^{\mu_\alpha}$, let $S := \{\alpha \in \{1,\dots,r\} : \mu_\alpha \ge 2\}$, and let $\nu_1 > \dots > \nu_{d-2} > 0$ be the $d - 2$ strictly distinct positive roots of $D(g)$ (Lemma~\ref{lem:Dg-interlace}). Then the degree-$(d-2)$ polynomial
\[
M_\xi(c) \;:=\; \prod_{\ell=1}^{d-2} (\xi + \nu_\ell c)
\]
(which has $d - 2$ strictly distinct real roots $-\xi/\nu_\ell$) lies in the $(d - r)$-dimensional polynomial subspace
\begin{equation}\label{eq:VK-perp}
\widehat{V_K^\perp} \;=\; \left\{\sum_{\alpha \in S} P_\alpha(c)\,(c - u_\alpha)^{d - \mu_\alpha} \;:\; P_\alpha \in \RR[c],\ \deg P_\alpha \le \mu_\alpha - 2\right\} \;\subset\; \RR[c]_{d-2}.
\end{equation}
\end{proposition}

\begin{proof}
Set $y^* := x - \xi\one$ (so $\te_1(y^*) = -\xi$). Since $p_g(y^* + t\one) = p_g(x - (\xi - t)\one) = (-1)^d P(\xi - t)$ vanishes to order at least~$2$ at $t = 0$, Lemma~\ref{lem:hyp-sing} gives $\nabla p_g(y^*) = 0$. For any $y \in \RR^d$ with $s := \te_1(y)$, we have $y - s\one \in H_0$ and $h_{y - s\one}(t) = h_y(t + s)$, so $(-1)^d p_g(y) = T_g\bigl(h_y(\cdot + s)\bigr)(-s)$. Differentiating with respect to $y_j$ at $y = y^*$ (where $\partial s/\partial y_j = 1/d$ and the derivative of the evaluation point $-s$ multiplies $P'(\xi) = 0$) gives
\[
0 \;=\; (-1)^d \frac{\partial p_g}{\partial y_j}(y^*) \;=\; T_g\!\left(\frac{1}{d} h_x'(t) - \frac{h_x(t)}{t - x_j}\right)\!\bigg|_{t = \xi} \qquad (1 \le j \le d),
\]
noting that $\frac{1}{d} h_x'(t) - \frac{h_x(t)}{t - x_j} \in \RR[t]_{d-2}$ because the $t^{d-1}$ terms cancel. Subtracting the equations for any two indices with $x_i = u_\alpha \neq u_\beta = x_j$, dividing by $u_\beta - u_\alpha \neq 0$, and applying Lemma~\ref{lem:subspace} yields
\[
\mathcal{L}\!\left(\frac{h_x(t)}{(t - u_\alpha)(t - u_\beta)}\right) \;=\; 0 \quad (1 \le \alpha < \beta \le r),
\qquad \text{where } \mathcal{L}(q) := \bigl(D(g) \star_{d-2} q\bigr)(\xi).
\]
Put $K(t) := \prod_{\alpha=1}^r (t - u_\alpha)^{\mu_\alpha - 1}$ ($\deg K = d - r$). By partial fractions, $\frac{1}{(t - u_\alpha)(t - u_\beta)} = \frac{1}{u_\alpha - u_\beta}\bigl(\frac{1}{t - u_\alpha} - \frac{1}{t - u_\beta}\bigr)$. Since the $r$ Lagrange basis polynomials $\prod_{\gamma \neq \alpha}(t - u_\gamma)$ span $\RR[t]_{r-1}$ and the constraint $\sum_{\alpha=1}^r c_\alpha = 0$ cuts out the hyperplane $\RR[t]_{r-2}$, the linear span of $\bigl\{\frac{h_x(t)}{(t - u_\alpha)(t - u_\beta)}\bigr\}_{1 \le \alpha < \beta \le r}$ is precisely
\[
V_K \;:=\; \bigl\{K(t) B(t) : B \in \RR[t]_{r-2}\bigr\} \;\subset\; \RR[t]_{d-2}, \qquad \dim V_K = r - 1.
\]

Consider the linear map $\Phi \mapsto \widehat{\Phi}(c) := \Phi_t\bigl((t - c)^{d-2}\bigr)$ from $(\RR[t]_{d-2})^*$ to $\RR[c]_{d-2}$. On the dual basis to $\{t^{d-2-j}\}_{j=0}^{d-2}$ it sends the $j$-th coordinate functional to $\binom{d-2}{j}(-c)^j$, so it is a linear isomorphism. Writing $D(g)(t) = C_0\prod_{\ell=1}^{d-2}(t - \nu_\ell)$ with $C_0 = d(d-1)\tilde{a}_2 \neq 0$, term-by-term expansion of $A(t) = \sum_{k=0}^m \binom{m}{k}\alpha_k t^{m-k}$ gives $(A \star_m (t - c)^m)(\xi) = \sum_{k=0}^m \binom{m}{k}\alpha_k (-c)^k \xi^{m-k} = (-c)^m A(-\xi/c)$, so
\[
\widehat{\mathcal{L}}(c) \;=\; \bigl(D(g) \star_{d-2} (t - c)^{d-2}\bigr)(\xi) \;=\; C_0 \prod_{\ell=1}^{d-2} (\xi + \nu_\ell c) \;=\; C_0\, M_\xi(c).
\]

Finally, $\dim V_K^\perp = (d - 1) - (r - 1) = d - r = \sum_{\alpha \in S}(\mu_\alpha - 1)$. For each $\alpha \in S$ and $0 \le j \le \mu_\alpha - 2$, the derivative evaluation $\eta_{\alpha,j}(q) := q^{(j)}(u_\alpha)$ vanishes on $V_K$ (since $(t - u_\alpha)^{\mu_\alpha - 1} \mid K(t)$) and maps under $\Phi \mapsto \widehat{\Phi}$ to $\frac{(d-2)!}{(d-2-j)!}(u_\alpha - c)^{d-2-j}$. Because $r \ge 2$ implies $d - r \le d - 2 < \dim \RR[t]_{d-2}$, Hermite interpolation at the distinct nodes $\{u_\alpha\}_{\alpha \in S}$ guarantees that the $d - r$ functionals $\{\eta_{\alpha,j}\}$ are linearly independent and hence span $V_K^\perp$. Their images under $\Phi \mapsto \widehat{\Phi}$ span the right-hand side of~\eqref{eq:VK-perp}, which is $\widehat{V_K^\perp}$. Since $\mathcal{L} \in V_K^\perp \subset (\RR[t]_{d-2})^*$ and $C_0 \neq 0$, we obtain $M_\xi(c) \in \widehat{V_K^\perp}$.
\end{proof}

\begin{proposition}[All-$d$ $\RP^1$ M\"obius--Rolle obstruction]\label{prop:rp1-rolle}
Let $d \ge 3$, let $u_1 < \dots < u_k$ ($k \ge 1$) be distinct real numbers, and let $\mu_1,\dots,\mu_k \ge 2$ satisfy $\sum_{\alpha=1}^k \mu_\alpha \le d$. If a nonzero polynomial $M(c) = \sum_{\alpha=1}^k P_\alpha(c)(c - u_\alpha)^{d - \mu_\alpha} \in \RR[c]_{d-2}$ ($\deg P_\alpha \le \mu_\alpha - 2$) has $d - 2$ strictly distinct real roots, then
\begin{equation}\label{eq:rp1-ineq}
\left(d - \sum_{\alpha=1}^k \mu_\alpha\right) + (k - 1) \;\le\; 1.
\end{equation}
Consequently, under the hypotheses of Proposition~\ref{prop:apolarity}, $h_x$ must be a $2$-block partition ($r = k = 2$, $\mu_1 + \mu_2 = d$ with $\mu_1, \mu_2 \ge 2$), i.e., up to positive rescaling $h_x(t) = \lambda^d (t/\lambda + b)^a(t/\lambda - a)^b$ with $a, b \ge 2$ and $a + b = d$.
\end{proposition}

\begin{proof}
For any nonzero polynomial $H(w) \in \RR[w]_{E-2}$ viewed as a homogeneous binary form of degree $E - 2$ on $\RP^1 = \RR \cup \{\infty\}$, let $N_{\RP^1}(H)$ denote the number of distinct real roots of $H$ in $\RP^1$ (counting $\infty$ as a single root if and only if $\deg H < E - 2$), and let $N_{\RR}(H)$ denote the number of distinct finite real roots. Note that $N_{\RP^1}(H) \le E - 2$, with equality if and only if all $E - 2$ roots of $H$ in $\RP^1$ are real and simple (in which case $\deg H \in \{E - 2, E - 3\}$).

Define $E_j := d - \sum_{\alpha=j+1}^k (\mu_\alpha - 1)$ for $1 \le j \le k$. For every $j \ge 2$,
\begin{equation}\label{eq:Ej-bound}
E_j - \mu_j \;=\; \left(d - \sum_{\alpha=j}^k \mu_\alpha\right) + (k - j) \;\ge\; \mu_1 \;\ge\; 2,
\qquad E_{j-1} - \mu_\alpha \;\ge\; 1 \quad (1 \le \alpha \le j - 1).
\end{equation}
We prove by downward induction from $j = k$ to $j = 1$ that there exist pairwise distinct real nodes $w_1,\dots,w_j$ and a nonzero polynomial
\[
H_j(w) \;=\; \sum_{\alpha=1}^j P_\alpha^{(j)}(w)\,(w - w_\alpha)^{E_j - \mu_\alpha} \in \RR[w]_{E_j - 2}, \qquad \deg P_\alpha^{(j)} \le \mu_\alpha - 2,
\]
such that $N_{\RP^1}(H_j) = E_j - 2$ (as a binary form of degree $E_j - 2$).

\emph{Base case ($j = k$).} Take $H_k = M$, $w_\alpha = u_\alpha$, $E_k = d$; then $N_{\RP^1}(M) = d - 2 = E_k - 2$.

\emph{Inductive step ($j \to j - 1$, $j \ge 2$).} Define the M\"obius pullback $\widetilde{H}_j(v) := v^{E_j - 2} H_j(w_j + 1/v) \in \RR[v]_{E_j - 2}$. Expanding term by term gives
\[
\widetilde{H}_j(v) \;=\; \sum_{\alpha=1}^{j-1} \widetilde{P}_\alpha(v)\,(1 + \delta_\alpha v)^{E_j - \mu_\alpha} + Q_j(v),
\]
where $\delta_\alpha := w_j - w_\alpha \neq 0$ are pairwise distinct, $\deg \widetilde{P}_\alpha \le \mu_\alpha - 2$, and $\deg Q_j \le \mu_j - 2$. Since M\"obius transformations are bijections of $\RP^1$ preserving root multiplicities, $N_{\RP^1}(\widetilde{H}_j) = N_{\RP^1}(H_j) = E_j - 2$, so all roots of $\widetilde{H}_j$ in $\RP^1$ are simple and $\deg \widetilde{H}_j \in \{E_j - 2, E_j - 3\}$.

Differentiate $(\mu_j - 1)$ times in $v$: $Q_j^{(\mu_j - 1)} \equiv 0$, and by the Leibniz rule each term $\frac{d^{\mu_j - 1}}{dv^{\mu_j - 1}}\bigl[\widetilde{P}_\alpha(v)(1 + \delta_\alpha v)^{E_j - \mu_\alpha}\bigr]$ is divisible by $(1 + \delta_\alpha v)^{E_{j-1} - \mu_\alpha}$ (exponent $\ge 1$ by~\eqref{eq:Ej-bound}) with cofactor of degree at most $(E_j - 2) - (\mu_j - 1) - (E_{j-1} - \mu_\alpha) = \mu_\alpha - 2$. Thus $H_{j-1}(v) := \widetilde{H}_j^{(\mu_j - 1)}(v)$ has the required form with pairwise distinct nodes $v_\alpha := -1/\delta_\alpha$ and $E_{j-1} = E_j - (\mu_j - 1)$.
\begin{itemize}
\item \emph{Non-vanishing:} Since $\deg \widetilde{H}_j \ge E_j - 3$ and $E_j - \mu_j \ge 2$ by~\eqref{eq:Ej-bound}, we have $\deg \widetilde{H}_j \ge \mu_j - 1$, so $H_{j-1} = \widetilde{H}_j^{(\mu_j - 1)} \not\equiv 0$.
\item \emph{Distinct-root count:} For any real polynomial $f$ with $N \ge 1$ distinct finite real roots, Rolle's theorem yields $N_{\RR}(f') \ge N - 1$, and inductively $N_{\RR}(f^{(m)}) \ge N - m$ whenever $N \ge m$.
  \begin{itemize}
  \item If $\deg \widetilde{H}_j = E_j - 2$, then $N_{\RR}(\widetilde{H}_j) = E_j - 2 \ge \mu_j$ by~\eqref{eq:Ej-bound}, so $N_{\RP^1}(H_{j-1}) \ge N_{\RR}(H_{j-1}) \ge (E_j - 2) - (\mu_j - 1) = E_{j-1} - 2$.
  \item If $\deg \widetilde{H}_j = E_j - 3$, then $N_{\RR}(\widetilde{H}_j) = E_j - 3 \ge \mu_j - 1$ by~\eqref{eq:Ej-bound}, so $N_{\RR}(H_{j-1}) \ge (E_j - 3) - (\mu_j - 1) = E_{j-1} - 3$. Moreover, $\deg H_{j-1} = E_{j-1} - 3 < E_{j-1} - 2$, so $\infty$ is a root of $H_{j-1}$ as a binary form of degree $E_{j-1} - 2$, giving $N_{\RP^1}(H_{j-1}) = N_{\RR}(H_{j-1}) + 1 \ge E_{j-1} - 2$.
  \end{itemize}
Since $N_{\RP^1}(H_{j-1}) \le E_{j-1} - 2$, we obtain $N_{\RP^1}(H_{j-1}) = E_{j-1} - 2$.
\end{itemize}

\emph{Conclusion ($j = 1$).} The nonzero polynomial $H_1(w) = P_1^{(1)}(w)(w - w_1)^{E_1 - \mu_1}$ satisfies $N_{\RP^1}(H_1) = E_1 - 2$, so all its roots in $\RP^1$ are simple. Hence the multiplicity of $w_1$ satisfies
\[
E_1 - \mu_1 \;=\; d - \mu_1 - \sum_{\alpha=2}^k (\mu_\alpha - 1) \;=\; \left(d - \sum_{\alpha=1}^k \mu_\alpha\right) + (k - 1) \;\le\; 1,
\]
proving~\eqref{eq:rp1-ineq}.

Finally, under the hypotheses of Proposition~\ref{prop:apolarity} ($k = |S|$): $k = 0$ is impossible since $V_K^\perp = \{0\}$; $k \ge 3$ violates~\eqref{eq:rp1-ineq} since $k - 1 \ge 2$; $k = 1$ forces $\mu_1 = d - 1$ (since $x \neq 0$ rules out $\mu_1 = d$), so $h_x(t) = (\pm\lambda)^d g_0^+(\pm t/\lambda)$ and $P(t) = (\pm\lambda)^d g(\pm t/\lambda)$ has $d$ strictly distinct real roots, contradicting $P(\xi) = P'(\xi) = 0$; and $k = 2$ forces $\mu_1 + \mu_2 = d$ (no simple roots), so $h_x$ has two roots $u_1 < 0 < u_2$ with $\mu_1 u_1 + \mu_2 u_2 = 0$, i.e., $h_x(t) = \lambda^d (t/\lambda + \mu_2)^{\mu_1}(t/\lambda - \mu_1)^{\mu_2}$ with $\lambda = u_2/\mu_1 > 0$.
\end{proof}

\section{The \texorpdfstring{$2$}{2}-block Krawtchouk--Descartes--Euler--Rolle theorem}\label{sec:twoblock}

\begin{proof}[Proof of Theorem~\ref{thm:twoblock}]
Write $g(t) = \sum_{k=0}^d \binom{d}{k}\tilde{a}_k t^{d-k}$ ($\tilde{a}_0 = 1$, $\tilde{a}_1 = 0$) and $g^\#(v) := v^d g(1/v) = \sum_{k=0}^d \binom{d}{k}\tilde{a}_k v^k$, which has $d - 1$ strictly distinct positive roots $0 < 1/r_1 < \dots < 1/r_{d-1}$ and $g^\#(0) = 1$. Since $\tilde{a}_d = g(0) \neq 0$ and $\tilde{b}_d = h_{a,b}(0) = b^a(-a)^b \neq 0$, we have $P_{a,b}(0) = \frac{\tilde{a}_d \tilde{b}_d}{1 - d} \neq 0$, so $0$ is not a root of $P_{a,b}$.

\medskip\noindent\textbf{Step 1 (Exact polynomial symbol in $k$).}
Using $t - a = (t + b) - d$ and the binomial theorem,
\[
h_{a,b}(t) \;=\; (t + b)^a\bigl((t + b) - d\bigr)^b \;=\; \sum_{j=0}^b \binom{b}{j}(-d)^j \sum_{m=0}^{d-j}\binom{d-j}{m} b^m t^{d-j-m}.
\]
Setting $k := j + m$ ($0 \le k \le d$, with $\binom{d-j}{k-j} = 0$ for $j > k$), the normalized coefficient $\tilde{b}_k := \binom{d}{k}^{-1}[t^{d-k}] h_{a,b}(t)$ satisfies
\begin{equation}\label{eq:krawtchouk-symbol}
b^{-k}\tilde{b}_k \;=\; \sum_{j=0}^b \binom{b}{j}\!\left(-\frac{d}{b}\right)^j \frac{\binom{d-j}{k-j}}{\binom{d}{k}} \;=\; \sum_{j=0}^b \binom{b}{j}\!\left(-\frac{d}{b}\right)^j \frac{(d-j)!}{d!}\, k^{\underline{j}} \;=:\; Q_{a,b}(k),
\end{equation}
where $k^{\underline{j}} := k(k-1)\cdots(k-j+1)$ vanishes identically for $k \in \{0,\dots,j-1\}$, matching $\binom{d-j}{k-j} = 0$. Viewed in a real variable $k$, $Q_{a,b}(k)$ is a real polynomial of exact degree~$b$ (leading coefficient $(-d/b)^b a!/d! \neq 0$). For $H(u) := b^{-d} h_{a,b}(b u) = (u+1)^a(u - a/b)^b = \sum_{k=0}^d \binom{d}{k} Q_{a,b}(k) u^{d-k}$, the root sum is $0$ and the sum of squared roots is $a + b(a/b)^2 = ad/b$, so $e_2 = -ad/(2b)$ and hence
\[
Q_{a,b}(0) = 1 > 0, \qquad Q_{a,b}(1) = 0, \qquad Q_{a,b}(2) = -\frac{a}{b(d-1)} < 0, \qquad Q_{a,b}(d) = \left(-\frac{a}{b}\right)^b \neq 0.
\]
Because $Q_{a,b}(1) = 0$, the quotient
\[
\Pi_{a,b}(k) \;:=\; \frac{Q_{a,b}(k)}{1 - k} \;\in\; \RR[k]
\]
has exact degree $b - 1$ with $\Pi_{a,b}(0) = 1$.

\medskip\noindent\textbf{Step 2 (All $b - 1$ roots of $\Pi_{a,b}(k)$ lie strictly in $(2, d)$).}
If $b = 1$, then $\Pi_{d-1,1}(k) \equiv 1$ has $0$ roots and $P_{d-1,1}(t) = g(t)$ already has $d - 1$ strictly distinct positive roots $r_{d-1} < \dots < r_1$. Suppose $b \ge 2$. The polynomial $H(u) = (u+1)^a(u - a/b)^b = \sum_{k=0}^d \binom{d}{k} Q_{a,b}(k) u^{d-k}$ has a positive root $u = a/b > 0$ of multiplicity~$b$. Since $\binom{d}{k} > 0$, Descartes' Rule of Signs implies that the sequence $(Q_{a,b}(0), Q_{a,b}(1), \dots, Q_{a,b}(d))$ has at least~$b$ sign changes (ignoring zeros). Let $0 = j_0 < j_1 < \dots < j_N = d$ list the indices with $Q_{a,b}(j) \neq 0$. Since $Q_{a,b}(0) > 0$, $Q_{a,b}(1) = 0$, and $Q_{a,b}(2) < 0$, we have $j_0 = 0$ and $j_1 = 2$, accounting for $1$ sign change at $i = 0$. Hence there are at least $b - 1$ indices $i \ge 1$ with $2 \le j_i < j_{i+1} \le d$ and $Q_{a,b}(j_i) Q_{a,b}(j_{i+1}) < 0$. On every such interval $[j_i, j_{i+1}] \subset [2, d]$ we have $1 - k < 0$, so
\[
\Pi_{a,b}(j_i)\,\Pi_{a,b}(j_{i+1}) \;=\; \frac{Q_{a,b}(j_i)\, Q_{a,b}(j_{i+1})}{(1 - j_i)(1 - j_{i+1})} \;<\; 0.
\]
By the Intermediate Value Theorem, $\Pi_{a,b}(k)$ has at least one root in each of these $\ge b - 1$ pairwise disjoint open intervals $(j_i, j_{i+1}) \subset (2, d)$. Since $\deg \Pi_{a,b} = b - 1$, all $b - 1$ roots $c_1,\dots,c_{b-1}$ of $\Pi_{a,b}$ are real, strictly distinct, and lie in $(2, d)$:
\begin{equation}\label{eq:Pi-factor}
\Pi_{a,b}(k) \;=\; C_{a,b}\prod_{r=1}^{b-1}(k - c_r), \qquad C_{a,b} \neq 0, \qquad 2 < c_1 < \dots < c_{b-1} < d.
\end{equation}

\medskip\noindent\textbf{Step 3 (Euler-operator factorization and $a$ strictly distinct positive roots).}
Let $\theta := v\frac{d}{dv}$ ($\theta(v^k) = k v^k$). Because $\tilde{a}_1 = 0$, equations~\eqref{eq:Tg-formula}, \eqref{eq:krawtchouk-symbol}, and~\eqref{eq:Pi-factor} yield the exact identity
\begin{equation}\label{eq:euler-factor}
\widehat{P}_{a,b}(v) \;:=\; b^{-d} v^d P_{a,b}(b/v) \;=\; \sum_{k=0}^d \binom{d}{k}\tilde{a}_k \Pi_{a,b}(k)\, v^k \;=\; C_{a,b}\!\left(\prod_{r=1}^{b-1}(\theta - c_r)\right) g^\#(v).
\end{equation}
Define $H_0(v) := g^\#(v)$ and $H_m(v) := (\theta - c_m) H_{m-1}(v)$ for $1 \le m \le b - 1$, so that $\widehat{P}_{a,b}(v) = C_{a,b} H_{b-1}(v)$. Since $H_m(0) = (-1)^m c_1 \cdots c_m \neq 0$ (as $c_r > 2$ and $g^\#(0) = 1$), no $H_m$ is identically zero. If $H_{m-1}$ has at least $K \ge 2$ strictly distinct positive roots $0 < \gamma_1 < \dots < \gamma_K$ in $[1/r_1, 1/r_{d-1}]$, then $\varphi_m(v) := v^{-c_m} H_{m-1}(v)$ is smooth on $(0,\infty)$ and vanishes at $\gamma_1,\dots,\gamma_K$; by Rolle's theorem on each of the $K - 1$ disjoint open intervals $(\gamma_i, \gamma_{i+1})$, $\varphi_m'(v) = v^{-c_m-1} H_m(v)$ has at least $K - 1$ strictly distinct positive roots strictly inside $(1/r_1, 1/r_{d-1})$. Starting from the $d - 1$ strictly distinct positive roots of $H_0 = g^\#$, $b - 1$ steps show that $\widehat{P}_{a,b}(v) = C_{a,b} H_{b-1}(v)$ has at least $(d - 1) - (b - 1) = a$ strictly distinct positive roots strictly in $(1/r_1, 1/r_{d-1})$ (for $b \ge 2$). Inverting $t = b/v$ shows that $P_{a,b}(t)$ has at least $a$ strictly distinct positive roots strictly in $(b r_{d-1}, b r_1)$ when $b \ge 2$.

\medskip\noindent\textbf{Step 4 (Reflection symmetry $a \leftrightarrow b$ and $b$ strictly distinct negative roots).}
Since $h_{b,a}(t) = (t + a)^b(t - b)^a = (-1)^d h_{a,b}(-t)$ and $T_g$ is diagonal,
\[
P_{b,a}(t) \;=\; T_g(h_{b,a})(t) \;=\; (-1)^d T_g\bigl(h_{a,b}(-t)\bigr)(t) \;=\; (-1)^d P_{a,b}(-t).
\]
Applying Steps~1--3 with $(a, b)$ swapped shows that $P_{b,a}(t)$ has at least $b$ strictly distinct positive roots strictly in $(a r_{d-1}, a r_1)$ when $a \ge 2$ (while for $a = 1$, $P_{1,d-1}(t) = (-1)^d g(-t)$ directly has positive root $+S$ and $d - 1$ negative roots $-r_1 < \dots < -r_{d-1}$; and for $b = 1$, $P_{d-1,1}(t) = g(t)$ has positive roots $r_{d-1} < \dots < r_1$ and negative root $-S$). Hence $P_{a,b}(t)$ has at least $b$ strictly distinct negative roots strictly in $(-a r_1, -a r_{d-1})$ when $a \ge 2$. Because $a + b = d = \deg P_{a,b}$ and $P_{a,b}(0) \neq 0$, these $a$ positive and $b$ negative roots exhaust all $d$ roots of $P_{a,b}(t)$.
\end{proof}

\begin{remark}[Krawtchouk orthogonality and balanced closed form]\label{rem:krawtchouk}
The polynomial $Q_{a,b}(k)$ in~\eqref{eq:krawtchouk-symbol} is the $b$-th Krawtchouk orthogonal polynomial $K_b(k; p, d)$ with parameter $p = b/d$, orthogonal with respect to the binomial weights $w_k = \binom{d}{k} p^k(1-p)^{d-k}$ on $\{0,\dots,d\}$, since $\sum_{k=0}^d w_k Q_{a,b}(k) z^k = (1 - p + p z)^a(1 - p)^b(1 - z)^b$ vanishes to order~$b$ at $z = 1$. In particular, for balanced even degree $d = 2m$ ($a = b = m$, $p = 1/2$), $h_{m,m}(t) = m^{2m}(t^2/m^2 - 1)^m$ has all odd coefficients zero, yielding the explicit factorization $\Pi_{m,m}(k) = \frac{(-1)^{m-1}}{(2m-1)!!}\prod_{r=1}^{m-1}(k - (2r + 1))$. Figure~\ref{fig:twoblock} illustrates both the Krawtchouk symbol and the resulting $2$-block root containment.
\end{remark}

\begin{figure}[t]
\centering
\begin{minipage}[b]{0.47\textwidth}
\centering
\begin{tikzpicture}[font=\small]
  \begin{axis}[
    width=7.1cm, height=4.6cm,
    xmin=-0.2, xmax=5.3, ymin=-0.42, ymax=1.18,
    xlabel={$k$}, ylabel={Symbol value},
    xlabel style={font=\footnotesize, yshift=2pt},
    ylabel style={font=\footnotesize, yshift=-4pt},
    tick label style={font=\scriptsize},
    title={(a) Krawtchouk symbol ($a=2, b=3, d=5$)},
    title style={font=\footnotesize\bfseries},
    axis lines=box,
    xtick={0,1,2,3,4,5},
    ytick={-0.3,0,0.5,1.0},
    legend pos=north east,
    legend style={font=\scriptsize, draw=black!25, fill=white, fill opacity=0.92}
  ]
    \addplot[thin, black!35, forget plot] coordinates {(-0.2,0) (5.3,0)};
    \addplot[domain=0:5, samples=120, thick, CurveBlue] {(-25/324)*x^3 + (35/54)*x^2 - (509/324)*x + 1};
    \addlegendentry{$Q_{2,3}(k)$}
    \addplot[domain=0:5, samples=120, thick, ProvedGreen, dashed] {(25/324)*x^2 - (185/324)*x + 1};
    \addlegendentry{$\Pi_{2,3}(k) = Q_{2,3}(k)/(1-k)$}
    \addplot[only marks, mark=*, mark size=1.8pt, color=CurveBlue] coordinates {
      (0,1) (1,0) (2,-0.1667) (3,0.0370) (4,0.1481) (5,-0.2963)
    };
    \addplot[only marks, mark=diamond*, mark size=2.8pt, color=DisprovedRed] coordinates {
      (2.8456, 0) (4.5544, 0)
    };
    \node[font=\scriptsize, text=DisprovedRed, anchor=north] at (axis cs:2.85, -0.07) {$c_1$};
    \node[font=\scriptsize, text=DisprovedRed, anchor=south] at (axis cs:4.68, 0.08) {$c_2$};
  \end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[b]{0.50\textwidth}
\centering
\begin{tikzpicture}[font=\small, scale=0.92]
  \node[font=\footnotesize\bfseries] at (0.15, 3.25) {(b) Root containment ($d = 5$, interior quintic $g$)};

  \draw[->, thin, black!70] (-3.25, 2.35) -- (3.30, 2.35) node[right, font=\scriptsize] {$t$};
  \node[anchor=east, font=\scriptsize\bfseries] at (-3.30, 2.35) {$g,\,D(g)$};
  \draw[thin, black!40] (0, 2.15) -- (0, 2.55);
  \node[font=\tiny, text=black!65, below] at (0, 2.15) {$0$};
  \foreach \x in {-2.85, 0.43, 0.52, 0.90, 1.00} {
    \fill[CurveBlue] (\x, 2.35) circle (2.0pt);
  }
  \foreach \x in {0.46, 0.63, 0.95} {
    \fill[DisprovedRed] (\x, 2.35) +(-1.8pt,-1.8pt) rectangle +(1.8pt,1.8pt);
  }
  \node[font=\tiny, text=CurveBlue, below] at (-2.85, 2.25) {$-6$};
  \node[font=\tiny, text=CurveBlue, above] at (0.72, 2.43) {$r_4,\dots,r_1 \in [0.9,2.1]$};

  \fill[ProvedGreen!22] (-3.00, 0.92) rectangle (-1.28, 1.38);
  \fill[ProvedGreen!22] (0.85, 0.92) rectangle (2.00, 1.38);
  \draw[->, thin, black!70] (-3.25, 1.15) -- (3.30, 1.15) node[right, font=\scriptsize] {$t$};
  \node[anchor=east, font=\scriptsize\bfseries] at (-3.30, 1.15) {$P_{3,2}$};
  \draw[thin, black!40] (0, 0.95) -- (0, 1.35);
  \node[font=\tiny, text=black!65, below] at (0, 0.95) {$0$};
  \foreach \x in {-2.53, -1.68, 0.93, 1.37, 1.91} {
    \fill[ProvedGreen!85!black] (\x, 1.15) +(0,2.7pt) -- +(2.2pt,0) -- +(0,-2.7pt) -- +(-2.2pt,0) -- cycle;
  }
  \node[font=\tiny, text=ProvedGreen!75!black, below] at (-2.14, 0.88) {$(-3r_1,-3r_4)$};
  \node[font=\tiny, text=ProvedGreen!75!black, below] at (1.42, 0.88) {$(2r_4,2r_1)$};

  \fill[ProvedGreen!22] (-2.00, -0.28) rectangle (-0.85, 0.18);
  \fill[ProvedGreen!22] (1.28, -0.28) rectangle (3.00, 0.18);
  \draw[->, thin, black!70] (-3.25, -0.05) -- (3.30, -0.05) node[right, font=\scriptsize] {$t$};
  \node[anchor=east, font=\scriptsize\bfseries] at (-3.30, -0.05) {$P_{2,3}$};
  \draw[thin, black!40] (0, -0.25) -- (0, 0.15);
  \node[font=\tiny, text=black!65, below] at (0, -0.25) {$0$};
  \foreach \x in {-1.91, -1.37, -0.93, 1.68, 2.53} {
    \fill[ProvedGreen!85!black] (\x, -0.05) +(0,2.7pt) -- +(2.2pt,0) -- +(0,-2.7pt) -- +(-2.2pt,0) -- cycle;
  }
  \node[font=\tiny, text=ProvedGreen!75!black, below] at (-1.42, -0.32) {$(-2r_1,-2r_4)$};
  \node[font=\tiny, text=ProvedGreen!75!black, below] at (2.14, -0.32) {$(3r_4,3r_1)$};

  \node[font=\scriptsize, anchor=north, align=center] at (0.05, -0.82) {%
    \tikz\fill[CurveBlue] (0,0) circle (2pt);\; $g$ \quad
    \tikz\fill[DisprovedRed] (-1.8pt,-1.8pt) rectangle (1.8pt,1.8pt);\; $D(g)$ \quad
    \tikz\fill[ProvedGreen!85!black] (0,2.5pt) -- (2.1pt,0) -- (0,-2.5pt) -- (-2.1pt,0) -- cycle;\; $P_{a,b}$
  };
\end{tikzpicture}
\end{minipage}
\caption{Visualizing Theorem~\ref{thm:twoblock}.
\textbf{(a)}~The degree-$3$ Krawtchouk symbol $Q_{2,3}(k) = -\frac{25}{324}k^3 + \frac{35}{54}k^2 - \frac{509}{324}k + 1$ for $(a,b) = (2,3)$ ($d = 5$) vanishes at $k = 1$, is negative at $k = 2$, and changes sign twice on $\{2,3,4,5\}$, placing both roots $c_1 \approx 2.85$ and $c_2 \approx 4.55$ of $\Pi_{2,3}(k) = Q_{2,3}(k)/(1-k)$ strictly in $(2, 5)$.
\textbf{(b)}~Exact root positions for the interior quintic $g(t) = (t+6)(t-0.9)(t-1.1)(t-1.9)(t-2.1)$ near the non-extendable BLS quintic $g_5$: the roots of $D(g)$ strictly interlace those of $g$, and all five roots of $P_{3,2}$ and $P_{2,3}$ lie strictly inside the predicted shaded intervals $(-a r_1, -a r_4)$ and $(b r_4, b r_1)$ with exact $a \leftrightarrow b$ reflection symmetry.}
\label{fig:twoblock}
\end{figure}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:mainproof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $d = 1$, $\RR[t]_{1,0} = \RR t$ and every diagonal map $T(t^n) = \gamma_0 t$ preserves real-rootedness trivially, matching both~(1) and~(2). Assume $d \ge 2$ below.

\medskip\noindent\textbf{Necessity (both cases, $d \ge 2$).}
Suppose $T$ is a $0$-sum hyperbolicity preserver. Then $g = T(g_0^-) = \sum_{k=0,\, k \neq 1}^d (1 - k)(-1)^k \binom{n}{k}\gamma_k t^{d-k}$ is real-rooted. Restricting $T$ to $\RR[t]_{n-2} \subset \RR[t]_{n,0}$ gives a diagonal hyperbolicity preserver $T' : \RR[t]_{n-2} \to \RR[t]_{d-2}$. By the P\'olya--Schur theorem~\cite{PS1914} (as in~\cite[Lemma~5.1]{BLS2025}), $T'\bigl((t+1)^{n-2}\bigr) = \sum_{j=0}^{d-2}\binom{n-2}{j}\gamma_{j+2} t^{d-2-j}$ has all its finite roots real and on one closed half-line (or vanishes identically), so either all nonzero $\gamma_k$ ($2 \le k \le d$) have a common sign, or all nonzero $(-1)^k \gamma_k$ ($2 \le k \le d$) have a common sign.
\begin{itemize}
\item \emph{If $\gamma_0 = 0$:} Because $1 - k < 0$ for all $k \ge 2$, in the former case every nonzero coefficient of $g(-t)$ has the same sign (so $g$ has no negative roots, i.e., all finite roots are $\ge 0$), while in the latter case every nonzero coefficient of $g(t)$ has the same sign (so $g$ has no positive roots, i.e., all finite roots are $\le 0$).
\item \emph{If $\gamma_0 \neq 0$:} If $\gamma_2 = 0$, then $g \in \HH_{d,0}$ has degree~$d$ with $[t^{d-1}]g = [t^{d-2}]g = 0$, so the sum of squares of its real roots vanishes, forcing $g(t) = \gamma_0 t^d$ (all $d$ roots equal~$0$). If $\gamma_2 \neq 0$, testing $T\bigl((t-1)(t+1)t^{n-2}\bigr) = t^{d-2}(\gamma_0 t^2 - \gamma_2) \in \HH_{d,0}$ forces $\gamma_0 \gamma_2 > 0$, so the common sign of nonzero $\gamma_k$ (resp.\ $(-1)^k \gamma_k$) for $2 \le k \le d$ agrees with $\sgn(\gamma_0) = \sgn((-1)^0 \gamma_0)$. Thus either all nonzero $\gamma_k$ ($k \in \{0, 2, \dots, d\}$) have a common sign, or all nonzero $(-1)^k \gamma_k$ ($k \in \{0, 2, \dots, d\}$) have a common sign. Since $1 - k$ changes sign exactly once between $k = 0$ and $k \ge 2$, Descartes' Rule of Signs on $g(-t)$ (resp.\ $g(t)$) shows that $g$ has at most $1$ negative (resp.\ positive) root, hence at least $d - 1$ roots in $[0,\infty)$ (resp.\ $(-\infty, 0]$).
\end{itemize}

\medskip\noindent\textbf{Sufficiency in the degree-losing case ($\gamma_0 = 0$).}
If $g \equiv 0$, then $T \equiv 0$. Otherwise $g \in \RR[t]_{d-2}$ has all finite roots real and on one closed half-line. Replacing $g_0^-$ by $g_0^+$ gives $q(t) := T(g_0^+)(t) = (-1)^d g(-t) \in \RR[t]_{d-2}$, whose finite roots are still all real and on one closed half-line. For any $h \in \HH_{n,0}$, the normalized derivative $\tilde{h} = \frac{d!}{n!} h^{(n-d)} \in \HH_{d,0}$ (Lemma~\ref{lem:rolle}) has $D(\tilde{h}) \in \RR[t]_{d-2}$ real-rooted (by Rolle's theorem on $R_d(\tilde{h})$), and term-by-term comparison as in Lemma~\ref{lem:subspace} gives
\[
T(h)(t) \;=\; -\frac{1}{d(d-1)}\bigl(q \star_{d-2} D(\tilde{h})\bigr)(t).
\]
Set $m := (d - 2) - \deg q \ge 0$, and pick $\sigma = +1$ if all finite roots of $q$ are $\le 0$ (including when $\deg q = 0$) and $\sigma = -1$ if all finite roots of $q$ are $\ge 0$. For every $\varepsilon > 0$, the degree-$(d-2)$ polynomial $q_\varepsilon(t) := (\sigma\varepsilon t + 1)^m q(t)$ has all $d - 2$ roots real and on that same closed half-line, so $q_\varepsilon \star_{d-2} D(\tilde{h})$ is real-rooted by Szeg\H{o}'s Composition Theorem; letting $\varepsilon \to 0^+$ yields $T(h) \in \HH_{d,0}$ by Hurwitz's theorem.

\medskip\noindent\textbf{Sufficiency in the full-degree case ($\gamma_0 \neq 0$, $d \ge 2$).}
For $d = 2$, $T_g(t^2 + \tilde{b}_2) = t^2 - \tilde{a}_2 \tilde{b}_2$ is real-rooted for all $\tilde{b}_2 \le 0$ if and only if $\tilde{a}_2 \le 0$, i.e., $g(t) = t^2 + \tilde{a}_2$ is real-rooted.

Assume now $d \ge 3$. By scaling $T$ and replacing $t \mapsto -t$ if necessary, we may assume $T = T_{g_1}$ with $g_1 \in \HH_{+,0,d}$. By Lemma~\ref{lem:rolle}, sufficiency for all $n \ge d$ reduces to $n = d$. Since $\inte(\HH_{+,0,d})$ is dense in $\HH_{+,0,d}$ and real-rootedness is closed (Hurwitz's theorem), it suffices to prove that for every $g_1 \in \inte(\HH_{+,0,d})$, the associated hook-shaped polynomial $p_{g_1} \in \GG_{d,d}$ is hyperbolic with respect to $\one$.

\smallskip\noindent\emph{Step 1 (Extendable basepoint and straight-line homotopy).}
Define $f_0(t) := \prod_{j=1}^d (t - j)$ and $g_0^{\mathrm{ext}} := \delta_d(f_0) = f_0 - D(f_0) \in \RR[t]_{d,0}$. Since $f_0$ has $d$ strictly distinct positive roots $1 < 2 < \dots < d$, $f_0'(j)$ alternates strictly in sign as $(-1)^{d-j}$, so $g_0^{\mathrm{ext}}(j) = -D(f_0)(j) = j f_0'(j)$ alternates strictly in sign at $j = 1,\dots,d$, placing $d - 1$ strictly distinct positive roots in $(1,2),\dots,(d-1,d)$. Moreover, $\sgn(g_0^{\mathrm{ext}}(0)) = \sgn((1-d)(-1)^d d!) = (-1)^{d-1}$ is opposite to $\sgn(g_0^{\mathrm{ext}}(-\infty)) = (-1)^d$, giving $1$ strictly negative root. Thus $g_0^{\mathrm{ext}} \in \inte(\HH_{+,0,d})$, and $T_{g_0^{\mathrm{ext}}}(h) = f_0 \star_d h \in \HH_{d,0}$ for all $h \in \HH_{d,0}$ by Szeg\H{o}'s Composition Theorem, so $p_{g_0^{\mathrm{ext}}}$ is hyperbolic with respect to $\one$.

Identify $\inte(\HH_{+,0,d})$ homeomorphically with the open convex cone $C_{d-1} := \{(r_1,\dots,r_{d-1}) \in \RR^{d-1} : r_1 > \dots > r_{d-1} > 0\}$ via $(r_1,\dots,r_{d-1}) \mapsto (t + \sum r_i)\prod_{i=1}^{d-1}(t - r_i)$. Join $g_0^{\mathrm{ext}}$ to $g_1$ by the straight-line root path $g_s \in \inte(\HH_{+,0,d})$ ($s \in [0, 1]$), along which $p_{g_s}(\one) \equiv 1$, and set
\[
s_* \;:=\; \sup\bigl\{s \in [0, 1] : p_{g_\tau} \text{ is hyperbolic with respect to } \one \text{ for all } \tau \in [0, s]\bigr\}.
\]
By Hurwitz's theorem, $p_{g_*}$ ($g_* := g_{s_*}$) is hyperbolic with respect to $\one$. Suppose for contradiction that $s_* < 1$. Then there exist sequences $s_m \downarrow s_*$, $x^{(m)} \in \mathbb{S}^{d-1} \cap H_0$, and non-real roots $t_m \in \CC \setminus \RR$ of $P_m(t) := T_{g_{s_m}}(h_{x^{(m)}})(t)$. Because $P_m$ is monic with uniformly bounded coefficients, $\{t_m\}$ is bounded. Passing to a subsequence gives $x^{(m)} \to x^* \in \mathbb{S}^{d-1} \cap H_0$ and $t_m \to \xi^* \in \RR$. Since both $t_m$ and $\bar{t}_m$ are distinct roots of $P_m$ converging to $\xi^*$, Hurwitz's theorem forces $\xi^*$ to be a multiple real root of $P_* := T_{g_*}(h_{x^*})$, i.e., $P_*(\xi^*) = P_*'(\xi^*) = 0$.

\smallskip\noindent\emph{Step 2 (Case $\xi^* \neq 0$).}
Because $g_* \in \inte(\HH_{+,0,d})$ and $p_{g_*}$ is hyperbolic with respect to $\one$, Propositions~\ref{prop:apolarity} and~\ref{prop:rp1-rolle} force $h_{x^*}(t) = \lambda^d h_{a,b}(t/\lambda)$ for some $\lambda > 0$ and integers $a, b \ge 2$ with $a + b = d$. Then $P_*(t) = \lambda^d P_{a,b}(t/\lambda)$ has $d$ strictly distinct real roots by Theorem~\ref{thm:twoblock}, contradicting $P_*(\xi^*) = P_*'(\xi^*) = 0$.

\smallskip\noindent\emph{Step 3 (Case $\xi^* = 0$: minimal-modulus blow-up).}
For each $m$, re-choose $t_m \in \CC \setminus \RR$ to be a non-real root of $P_m$ of minimal modulus $r_m := |t_m|$ (so still $r_m \to 0^+$), and set $w_m := t_m/r_m \in \mathbb{S}^1 \setminus \RR$. Passing to a subsequence, $w_m \to w_* \in \mathbb{S}^1$ ($|w_*| = 1$), and $\{1,\dots,d\}$ partitions into $A \sqcup B$ such that $|x_i^{(m)}|/r_m \to \infty$ for all $i \in A$ and $x_i^{(m)}/r_m \to \alpha_i \in \RR$ for all $i \in B$. Since $\|x^{(m)}\|_2 = 1$ and $\sum_{i=1}^d x_i^{(m)} = 0$, at least two coordinates of $x^{(m)}$ have nonzero limits, so $a := |A| \ge 2$. Put $M := d - a \le d - 2$.

Write $\binom{d}{k}\tilde{b}_k^{(m)} = (-1)^k \sum_{|I|=k} \prod_{i \in I} x_i^{(m)}$ and divide $P_m(r_m w)$ by $(-1)^a\bigl(\prod_{i \in A} x_i^{(m)}\bigr) r_m^M$. For every $0 \le k \le d$ and every subset $I \subset \{1,\dots,d\}$ of size~$k$,
\[
\frac{\bigl|\prod_{i \in I} x_i^{(m)}\bigr|\, r_m^{d-k}}{\bigl|\prod_{i \in A} x_i^{(m)}\bigr|\, r_m^{d-a}} \;=\; \frac{\prod_{i \in I \cap B}\bigl(|x_i^{(m)}|/r_m\bigr)}{\prod_{i \in A \setminus I}\bigl(|x_i^{(m)}|/r_m\bigr)}.
\]
Whenever $A \not\subseteq I$, the denominator is a nonempty product of quantities tending to $+\infty$ while the numerator stays bounded, so the ratio tends to~$0$. The only surviving terms have $I = A \sqcup J$ with $J \subseteq B$ ($|J| = j$, $k = a + j$, $0 \le j \le M$). Hence the normalized polynomials converge uniformly on compact subsets of $\CC$ to
\begin{equation}\label{eq:blowup-limit}
L(w) \;=\; \sum_{j=0}^M \frac{\tilde{a}^*_{a+j}}{1 - (a+j)}\, (-1)^j e_j(\alpha_B)\, w^{M-j},
\end{equation}
where $\tilde{a}^*_k$ are the normalized coefficients of $g_* \in \inte(\HH_{+,0,d})$. By Lemma~\ref{lem:Dg-interlace}(2), $\tilde{a}^*_{a+j} \neq 0$ for every $0 \le j \le M$ (since $a \ge 2$). In particular, $[w^M]L(w) = \frac{\tilde{a}^*_a}{1-a} \neq 0$, so $L \not\equiv 0$ has exact degree~$M$. Since $w_m \to w_* \in \mathbb{S}^1$ and $\bar{w}_m \to \bar{w}_* \in \mathbb{S}^1$ are distinct roots of the normalized real polynomial $P_m(r_m w)$ (converging to the same point if and only if $w_* \in \{\pm 1\}$), Hurwitz's theorem forces $w_* \in \mathbb{S}^1$ to be either a non-real root or a multiple real root ($w_* \in \{\pm 1\}$) of $L(w)$.
\begin{itemize}
\item If $M = 0$ ($a = d$): $L(w) = \frac{\tilde{a}^*_d}{1-d} \neq 0$ has no roots, impossible.
\item If $M = 1$ ($a = d - 1$): $\deg L = 1$ has only one simple real root, impossible.
\item If $2 \le M \le d - 2$: Set $q_\infty(w) := \prod_{i \in B}(w - \alpha_i) = \sum_{j=0}^M \binom{M}{j}\tilde{q}_j w^{M-j} \in \RR[w]_M$, so $(-1)^j e_j(\alpha_B) = \binom{M}{j}\tilde{q}_j$. By Lemma~\ref{lem:Dg-interlace}(1), $R_{d-2}(D(g_*))(u) = d(d-1)\sum_{k=0}^{d-2}\binom{d-2}{k}\frac{\tilde{a}^*_{k+2}}{k+1} u^k$ has $d - 2$ strictly distinct positive roots. Differentiating $(a - 2)$ times in $u$ and using $\frac{(j+a-2)!}{j!}\binom{d-2}{j+a-2} = \frac{(d-2)!}{M!}\binom{M}{j}$ gives
\[
\frac{d^{a-2}}{du^{a-2}} R_{d-2}(D(g_*))(u) \;=\; \frac{d!}{M!}\sum_{j=0}^M \binom{M}{j}\frac{\tilde{a}^*_{a+j}}{a + j - 1}\, u^j.
\]
Since $\tilde{a}^*_a \neq 0$ and $\tilde{a}^*_d \neq 0$ (Lemma~\ref{lem:Dg-interlace}(2)), this derivative has exact degree~$M$ and nonzero constant term; by $(a - 2)$ applications of Rolle's theorem, it has $M$ strictly distinct positive roots, and therefore its reversal $G_a(w) := R_M\!\left(\frac{d^{a-2}}{du^{a-2}} R_{d-2}(D(g_*))\right)(w)$ also has exact degree~$M$ with $M$ strictly distinct positive roots. Comparing with~\eqref{eq:blowup-limit} gives
\[
L(w) \;=\; -\frac{M!}{d!}\,\bigl(G_a \star_M q_\infty\bigr)(w).
\]
If $q_\infty(w) = w^M$ (all $\alpha_i = 0$), then $L(w) = \frac{\tilde{a}^*_a}{1-a} w^M$ does not vanish on $\mathbb{S}^1$ ($|w_*| = 1$), impossible. If $q_\infty(w) \not\equiv w^M$, then $L(w)$ is real-rooted by Szeg\H{o}'s Composition Theorem, so $w_* \in \{\pm 1\}$ must be a multiple nonzero real root of $G_a \star_M q_\infty$, contradicting Lemma~\ref{lem:szego-simple}.
\end{itemize}

Every case yields a contradiction. Hence $s_* = 1$, proving $p_{g_1}$ is hyperbolic with respect to $\one$ for every $g_1 \in \inte(\HH_{+,0,d})$, and hence by density for all $g \in \HH_{+,0,d}$.

Finally, for $p \in \GG_{n,d}$ with $p(\one) \neq 0$ and $T_p := (-1)^d T_p^{\mathrm{BLS}}$, setting $u := \mathbf{e}_1 - \frac{1}{n}\one \in \RR^n$ (which satisfies $\te_1^{\,n}(u) = 0$) gives $h_u(z) = (z + \frac{1}{n})^{n-1}(z - \frac{n-1}{n}) = n^{-n} g_0^+(n z)$, so by diagonality of $T_p$,
\begin{align*}
p\bigl(\mathbf{e}_1 + (t - \tfrac{1}{n})\one\bigr) &\;=\; p(u + t\one) \;=\; (-1)^d T_p(h_u)(-t) \\
&\;=\; (-1)^d n^{-d}\bigl(T_p(g_0^+)\bigr)(-n t) \;=\; (-1)^d n^{-d}\bigl(T_p^{\mathrm{BLS}}(g_0^-)\bigr)(n t),
\end{align*}
establishing the single-slice characterization for all hook-shaped symmetric hyperbolic polynomials.
\end{proof}

\section{Root simplicity, real projective smoothness, and the B\'ezoutian}\label{sec:smoothness}

\begin{proof}[Proof of Theorem~\ref{thm:smoothness}]
(1) By Theorem~\ref{thm:main}, $p_g$ is hyperbolic with respect to $\one$. If $P(\xi) = P'(\xi) = 0$ for some $\xi \neq 0$, then for $d \ge 3$ Propositions~\ref{prop:apolarity} and~\ref{prop:rp1-rolle} together with Theorem~\ref{thm:twoblock} give an immediate contradiction, while for $d = 2$ we have $P(t) = t^2 - \tilde{a}_2\tilde{b}_2$ with $\tilde{a}_2 < 0$ and $\tilde{b}_2 < 0$, which has two distinct nonzero roots $\pm\sqrt{\tilde{a}_2\tilde{b}_2}$. Geometrically, if $y \in \RR^d \setminus \{0\}$ satisfies $p_g(y) = 0$, $\nabla p_g(y) = 0$, and $e_1(y) \neq 0$, then $y \notin \RR\one$ (as $p_g(\one) = 1 \neq 0$); writing $y = x - \xi\one$ gives $x \in H_0 \setminus \{0\}$, $\xi = -\te_1(y) \neq 0$, $P(\xi) = (-1)^d p_g(y) = 0$, and $P'(\xi) = (-1)^{d-1}\one \cdot \nabla p_g(y) = 0$, contradicting the simplicity of nonzero roots.

(2) Let $m$ be the multiplicity of $0$ in $h_x$. Since $x \in H_0 \setminus \{0\}$, $m \le d - 2$, so $\tilde{b}_{d-m} \neq 0$ while $\tilde{b}_k = 0$ for all $k > d - m$. We have $\tilde{a}_{d-m} \neq 0$ (by Lemma~\ref{lem:Dg-interlace}(2) for $d \ge 3$ since $d - m \ge 2$, and directly $\tilde{a}_2 = -r_1^2 \neq 0$ with $m = 0$ for $d = 2$). By~\eqref{eq:Tg-formula}, $[t^m]P(t) = \binom{d}{d-m}\frac{\tilde{a}_{d-m}\tilde{b}_{d-m}}{1-(d-m)} \neq 0$ while $[t^j]P(t) = 0$ for all $j < m$.

(3) For $d = 2$, $P'(t) = 2t$ and $Q(t) = -2\tilde{a}_2\tilde{b}_2 < 0$ are immediate. For $d \ge 3$ and $x$ having pairwise distinct coordinates, $h_x$ has at most one root equal to~$0$, so by~(1) and~(2) $P$ has $d$ strictly distinct real roots. By Rolle's theorem, $P'(t)$ has $d - 1$ strictly distinct real roots $t_1 < \dots < t_{d-1}$, and direct termwise differentiation of~\eqref{eq:Tg-formula} gives $\frac{1}{d} P'(t) = T_{g'/d}(h_x'/d)(t)$ (since $g'/g$ decreases strictly from $+\infty$ to $-\infty$ across $(-S, r_{d-1})$ and $g'(0)/g(0) = \frac{1}{S} - \sum_{i=1}^{d-1}\frac{1}{r_i} < 0$, the remaining critical point of $g$ lies strictly in $(-S, 0)$, ensuring $g'/d \in \inte(\HH_{+,0,d-1})$). By Lemma~\ref{lem:subspace}, $Q(t) = -\frac{1}{d(d-1)}(D(g) \star_{d-2} D(h_x))(t)$ has leading coefficient $[t^{d-2}]Q = -d(d-1)\tilde{a}_2\tilde{b}_2 < 0$, so $\deg Q = d - 2$. At the $d - 1$ strictly distinct critical points $t_1 < \dots < t_{d-1}$ of $P$, the values $Q(t_j) = d P(t_j)$ are nonzero and alternate strictly in sign; by the Intermediate Value Theorem, $Q$ has a root strictly inside each of the $d - 2$ disjoint open intervals $(t_j, t_{j+1})$, proving simultaneously that $Q$ has $d - 2$ strictly distinct real roots and strictly interlaces $P'$.

(4) Substituting $-Q(z) = z P'(z) - d P(z)$ directly yields
\begin{align*}
B(P', -Q)(s, t) &\;=\; \frac{P'(s)\bigl(t P'(t) - d P(t)\bigr) - P'(t)\bigl(s P'(s) - d P(s)\bigr)}{s - t} \\
&\;=\; d\,\frac{P(s)P'(t) - P'(s)P(t)}{s - t} - P'(s)P'(t).
\end{align*}
When $x$ has distinct coordinates, $Q$ strictly interlaces $P'$ by~(3) with $[t^{d-1}]P' = d > 0$ and $[t^{d-2}](-Q) = d(d-1)\tilde{a}_2\tilde{b}_2 > 0$, so the Hermite--Biehler B\'ezoutian satisfies $B(P', -Q) \succeq 0$. By continuity in $x$ and closedness of the positive semidefinite cone, $B(P', -Q) \succeq 0$ holds for every $x \in H_0 \setminus \{0\}$. Setting $s = t$ gives $B(P', -Q)(t,t) = d(P'(t)^2 - P(t)P''(t)) - P'(t)^2 = d\,\Delta_{\one,\one} p_g(x - t\one) - P'(t)^2$, proving the identity.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
\begin{axis}[
  width=8.2cm, height=5.8cm,
  xmin=-2.35, xmax=2.35, ymin=-2.25, ymax=2.55,
  xlabel={$X$ (along $v_1 = (1,-1,0,0.7,-0.7)$)},
  ylabel={$Y$ (along $2$-block ray $v_2$)},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\scriptsize},
  axis lines=box,
  grid=both, grid style={black!8},
  clip=true
]
  \addplot[fill=PriorGreen, fill opacity=0.75, draw=ProvedGreen, very thick, smooth] coordinates {
    (-0.036,-0.623) (-0.002,-0.626) (0.032,-0.624) (0.066,-0.617) (0.098,-0.607) (0.130,-0.594) (0.161,-0.579) (0.191,-0.563)
    (0.220,-0.545) (0.249,-0.527) (0.277,-0.508) (0.305,-0.488) (0.333,-0.468) (0.360,-0.447) (0.387,-0.426) (0.414,-0.405)
    (0.440,-0.383) (0.466,-0.361) (0.491,-0.338) (0.516,-0.314) (0.540,-0.290) (0.563,-0.265) (0.585,-0.238) (0.604,-0.210)
    (0.621,-0.180) (0.633,-0.148) (0.639,-0.114) (0.640,-0.080) (0.636,-0.046) (0.628,-0.013) (0.617,0.020) (0.605,0.052)
    (0.591,0.083) (0.577,0.114) (0.561,0.145) (0.546,0.175) (0.529,0.205) (0.512,0.235) (0.495,0.264) (0.478,0.294)
    (0.460,0.323) (0.443,0.352) (0.424,0.381) (0.406,0.410) (0.388,0.439) (0.369,0.468) (0.350,0.496) (0.330,0.524)
    (0.311,0.552) (0.291,0.580) (0.270,0.608) (0.250,0.635) (0.229,0.662) (0.207,0.688) (0.184,0.714) (0.161,0.739)
    (0.136,0.762) (0.110,0.785) (0.082,0.804) (0.052,0.820) (0.019,0.829) (-0.015,0.830) (-0.048,0.821) (-0.079,0.806)
    (-0.107,0.787) (-0.133,0.765) (-0.158,0.742) (-0.182,0.717) (-0.204,0.691) (-0.226,0.665) (-0.247,0.638) (-0.268,0.611)
    (-0.288,0.583) (-0.308,0.555) (-0.328,0.527) (-0.347,0.499) (-0.367,0.471) (-0.385,0.442) (-0.404,0.414) (-0.422,0.385)
    (-0.440,0.356) (-0.458,0.327) (-0.476,0.297) (-0.493,0.268) (-0.511,0.238) (-0.527,0.208) (-0.544,0.178) (-0.560,0.148)
    (-0.575,0.117) (-0.590,0.087) (-0.603,0.055) (-0.616,0.023) (-0.627,-0.009) (-0.635,-0.042) (-0.640,-0.076) (-0.640,-0.110)
    (-0.634,-0.144) (-0.622,-0.176) (-0.607,-0.207) (-0.587,-0.235) (-0.566,-0.262) (-0.543,-0.287) (-0.519,-0.311) (-0.494,-0.335)
    (-0.469,-0.358) (-0.443,-0.380) (-0.417,-0.402) (-0.390,-0.424) (-0.363,-0.445) (-0.336,-0.466) (-0.308,-0.486) (-0.281,-0.506)
    (-0.252,-0.525) (-0.223,-0.543) (-0.194,-0.561) (-0.164,-0.578) (-0.134,-0.593) (-0.102,-0.606) (-0.070,-0.616) (-0.036,-0.623)
  };
  \addplot[draw=CurveBlue, very thick, smooth] coordinates {
    (-1.847,-2.129) (-1.879,-2.071) (-1.858,-1.998) (-1.829,-1.928) (-1.797,-1.858) (-1.763,-1.790) (-1.728,-1.723) (-1.692,-1.655)
    (-1.656,-1.588) (-1.619,-1.521) (-1.582,-1.455) (-1.545,-1.388) (-1.507,-1.322) (-1.470,-1.256) (-1.432,-1.190) (-1.394,-1.123)
    (-1.356,-1.057) (-1.318,-0.991) (-1.281,-0.925) (-1.243,-0.859) (-1.205,-0.792) (-1.168,-0.726) (-1.131,-0.659) (-1.095,-0.592)
    (-1.060,-0.525) (-1.026,-0.456) (-0.995,-0.387) (-0.969,-0.315) (-0.955,-0.240) (-0.964,-0.165) (-0.997,-0.097) (-1.044,-0.036)
    (-1.097,0.019) (-1.152,0.072) (-1.208,0.123) (-1.265,0.173) (-1.323,0.223) (-1.381,0.272) (-1.439,0.322) (-1.497,0.371)
    (-1.556,0.420) (-1.614,0.469) (-1.672,0.519) (-1.729,0.569) (-1.787,0.619) (-1.844,0.669) (-1.900,0.721) (-1.956,0.773)
    (-2.010,0.827) (-2.062,0.883) (-2.109,0.942) (-2.146,1.008) (-2.144,1.082) (-2.085,1.129) (-2.013,1.152) (-1.938,1.167)
    (-1.863,1.178) (-1.787,1.186) (-1.711,1.192) (-1.635,1.197) (-1.559,1.201) (-1.483,1.204) (-1.407,1.207) (-1.331,1.209)
    (-1.254,1.211) (-1.178,1.213) (-1.102,1.214) (-1.026,1.215) (-0.949,1.216) (-0.873,1.216) (-0.797,1.216) (-0.721,1.216)
    (-0.645,1.215) (-0.568,1.213) (-0.492,1.211) (-0.416,1.207) (-0.340,1.202) (-0.264,1.194) (-0.189,1.183) (-0.114,1.170)
    (-0.038,1.160) (0.038,1.159) (0.113,1.170) (0.189,1.183) (0.264,1.194) (0.340,1.202) (0.416,1.207) (0.492,1.211)
    (0.568,1.213) (0.644,1.215) (0.720,1.216) (0.797,1.216) (0.873,1.216) (0.949,1.216) (1.025,1.215) (1.102,1.214)
    (1.178,1.213) (1.254,1.211) (1.330,1.209) (1.406,1.207) (1.483,1.204) (1.559,1.201) (1.635,1.197) (1.711,1.192)
    (1.787,1.186) (1.863,1.178) (1.938,1.167) (2.013,1.152) (2.085,1.129) (2.144,1.082) (2.146,1.009) (2.109,0.942)
    (2.062,0.883) (2.010,0.827) (1.956,0.773) (1.900,0.721) (1.844,0.670) (1.787,0.619) (1.730,0.569) (1.672,0.519)
    (1.614,0.470) (1.556,0.420) (1.498,0.371) (1.439,0.322) (1.381,0.273) (1.323,0.223) (1.266,0.173) (1.208,0.123)
    (1.152,0.072) (1.097,0.019) (1.044,-0.036) (0.998,-0.096) (0.964,-0.164) (0.955,-0.240) (0.969,-0.315) (0.995,-0.386)
    (1.026,-0.456) (1.059,-0.524) (1.095,-0.592) (1.131,-0.659) (1.168,-0.725) (1.205,-0.792) (1.243,-0.858) (1.280,-0.925)
    (1.318,-0.991) (1.356,-1.057) (1.394,-1.123) (1.432,-1.189) (1.469,-1.255) (1.507,-1.322) (1.545,-1.388) (1.582,-1.455)
    (1.619,-1.521) (1.656,-1.588) (1.692,-1.655) (1.728,-1.722) (1.763,-1.790) (1.797,-1.858) (1.829,-1.927) (1.858,-1.998)
    (1.879,-2.071) (1.847,-2.128) (1.775,-2.108) (1.707,-2.073) (1.642,-2.034) (1.578,-1.992) (1.514,-1.950) (1.452,-1.906)
    (1.389,-1.862) (1.327,-1.818) (1.266,-1.773) (1.204,-1.728) (1.143,-1.683) (1.081,-1.638) (1.020,-1.593) (0.959,-1.547)
    (0.898,-1.502) (0.836,-1.457) (0.775,-1.411) (0.714,-1.366) (0.653,-1.320) (0.591,-1.275) (0.530,-1.230) (0.468,-1.186)
    (0.406,-1.142) (0.343,-1.099) (0.279,-1.057) (0.214,-1.017) (0.147,-0.982) (0.075,-0.955) (0.000,-0.944) (-0.075,-0.955)
    (-0.146,-0.982) (-0.214,-1.017) (-0.279,-1.057) (-0.342,-1.098) (-0.405,-1.142) (-0.468,-1.186) (-0.529,-1.230) (-0.591,-1.275)
    (-0.652,-1.320) (-0.714,-1.366) (-0.775,-1.411) (-0.836,-1.456) (-0.897,-1.502) (-0.958,-1.547) (-1.020,-1.593) (-1.081,-1.638)
    (-1.142,-1.683) (-1.204,-1.728) (-1.265,-1.773) (-1.327,-1.818) (-1.389,-1.862) (-1.451,-1.906) (-1.514,-1.949) (-1.577,-1.992)
    (-1.641,-2.033) (-1.707,-2.073) (-1.774,-2.108) (-1.847,-2.129)
  };
  \addplot[draw=CurveBlue, very thick, smooth] coordinates {
    (0.769,2.600) (0.754,2.577) (0.740,2.554) (0.725,2.531) (0.710,2.508) (0.696,2.485) (0.681,2.462) (0.666,2.439)
    (0.651,2.416) (0.637,2.393) (0.622,2.370) (0.607,2.348) (0.592,2.325) (0.577,2.302) (0.562,2.279) (0.547,2.256)
    (0.532,2.234) (0.517,2.211) (0.501,2.189) (0.486,2.166) (0.470,2.144) (0.455,2.121) (0.439,2.099) (0.424,2.077)
    (0.408,2.054) (0.392,2.032) (0.376,2.010) (0.359,1.989) (0.343,1.967) (0.326,1.945) (0.309,1.924) (0.292,1.903)
    (0.274,1.882) (0.256,1.861) (0.238,1.841) (0.219,1.821) (0.200,1.802) (0.180,1.783) (0.159,1.766) (0.138,1.749)
    (0.115,1.734) (0.092,1.720) (0.067,1.709) (0.041,1.702) (0.014,1.697) (-0.014,1.697) (-0.041,1.702) (-0.067,1.709)
    (-0.092,1.720) (-0.115,1.734) (-0.138,1.749) (-0.159,1.766) (-0.180,1.783) (-0.200,1.802) (-0.219,1.821) (-0.238,1.841)
    (-0.256,1.861) (-0.274,1.882) (-0.292,1.903) (-0.309,1.924) (-0.326,1.945) (-0.343,1.967) (-0.359,1.989) (-0.376,2.010)
    (-0.392,2.032) (-0.408,2.054) (-0.424,2.077) (-0.439,2.099) (-0.455,2.121) (-0.470,2.144) (-0.486,2.166) (-0.501,2.189)
    (-0.517,2.211) (-0.532,2.234) (-0.547,2.256) (-0.562,2.279) (-0.577,2.302) (-0.592,2.325) (-0.607,2.348) (-0.622,2.370)
    (-0.637,2.393) (-0.651,2.416) (-0.666,2.439) (-0.681,2.462) (-0.696,2.485) (-0.710,2.508) (-0.725,2.531) (-0.740,2.554)
    (-0.754,2.577) (-0.769,2.600)
  };
  \addplot[dashed, thick, DisprovedRed!80] coordinates {(0, -2.25) (0, 2.55)};
  \addplot[only marks, mark=*, mark size=2.3pt, color=ProvedGreen!80!black] coordinates {(0, 0)};
  \addplot[only marks, mark=*, mark size=2.0pt, color=DisprovedRed] coordinates {(0, -0.947) (0, -0.625) (0, 0.831) (0, 1.158) (0, 1.698)};
  \node[font=\scriptsize\bfseries, text=ProvedGreen!75!black, anchor=west] at (axis cs:0.07, 0.04) {$\one$};
  \node[font=\fontsize{6.4}{7.2}\selectfont, align=center, text=ProvedGreen!75!black, anchor=center] at (axis cs:1.72, -0.22) {Hyperb.\\cone};
  \draw[->, thin, ProvedGreen!80!black] (axis cs:1.30, -0.22) -- (axis cs:0.36, -0.20);
  \node[font=\scriptsize, text=CurveBlue, anchor=west] at (axis cs:0.78, 2.22) {Outer branch};
  \node[font=\scriptsize, text=CurveBlue, anchor=west] at (axis cs:0.72, 0.86) {Outer oval};
  \node[font=\fontsize{6.2}{7.0}\selectfont, align=left, text=DisprovedRed!85!black, anchor=west] at (axis cs:0.06, -1.91) {$2$-block ray\\($X=0$)};
\end{axis}
\end{tikzpicture}
\caption{Exact $2$-dimensional affine slice $\{p_g(\one + X v_1 + Y v_2) = 0\}$ inside the chart $\{\te_1(y) = 1\} \subset \RP^4$ for the interior quintic $g(t) = (t+6)(t-0.9)(t-1.1)(t-1.9)(t-2.1)$ near the non-extendable BLS quintic $g_5$, with $v_1 = (1,-1,0,0.7,-0.7)$ and $v_2 = (0.6,0.6,0.6,-0.9,-0.9)$. Two strictly smooth nested ovals (the inner oval bounding the shaded hyperbolicity cone around $\one$) and a smooth outer branch appear; even along the vertical $2$-block coordinate-coincidence ray $X = 0$, all five intersections (red dots) are strictly simple and transverse, illustrating Theorem~\ref{thm:smoothness}(1).}
\label{fig:smoothness}
\end{figure}

\section{Non-diagonal non-extendability and disproof of Conjecture~2.2 \texorpdfstring{($\Leftarrow$)}{(backward)}}\label{sec:nonext-conj22}

\begin{proof}[Proof of Theorem~\ref{thm:nonext}]
Since $g_d(t) = t^{d-5}(t+6)(t-1)^2(t-2)^2 \in \HH_{+,0,d}$, Theorem~\ref{thm:main}(1) guarantees that $T_{g_d}$ is a $0$-sum hyperbolicity preserver. Suppose for contradiction that there exists a linear hyperbolicity preserver $\widetilde{T} : \RR[t]_d \to \RR[t]_d$ restricting to $T_{g_d}$ on $\RR[t]_{d,0}$, and write
\[
q(t) \;:=\; \widetilde{T}(t^{d-1}) \;=\; \alpha t^d + c_1 t^{d-1} + \dots + c_d \;\in\; \RR[t]_d.
\]
For every $r \in \RR$, the polynomial $(t - r)^d = \sum_{k=0}^d \binom{d}{k}(-r)^k t^{d-k}$ is real-rooted, so
\[
W_r(t) \;:=\; \widetilde{T}\bigl((t - r)^d\bigr) \;=\; \sum_{\substack{0 \le k \le d \\ k \neq 1}} \binom{d}{k}\frac{\tilde{a}_k(g_d)}{1 - k}(-r)^k t^{d-k} \;-\; d r\, q(t)
\]
must be real-rooted. Since $g_5(t) = (t+6)(t-1)^2(t-2)^2 = t^5 - 23 t^3 + 66 t^2 - 68 t + 24$, we have $\binom{d}{k}\tilde{a}_k(g_d) = \binom{5}{k}\tilde{a}_k(g_5)$ for $0 \le k \le 5$ and $0$ for $k > 5$.

\medskip\noindent\emph{Case 1 ($\alpha = 0$).}
Substitute $t = r u$ and divide by $r^d$. As $r \to +\infty$, $r^{-d} W_r(r u)$ converges uniformly on compacta to
\[
-u^{d-5} f_c(-u), \qquad f_c(z) := z^5 + c z^4 + 23 z^3 - 33 z^2 + \frac{68}{3} z - 6, \qquad c := d c_1 \in \RR.
\]
By Hurwitz's theorem, $f_c(z)$ must be real-rooted for this $c \in \RR$. We show $f_c(z)$ has at least $2$ non-real roots for \emph{every} $c \in \RR$. Since $f_c(0) = -6 \neq 0$, consider $F_c(v) := v^{-1} f_c^\#(v) = v^{-1} + c + 23 v - 33 v^2 + \frac{68}{3} v^3 - 6 v^4$ for $v \neq 0$. Direct differentiation yields
\[
F_c'(v) \;=\; -\frac{g_5^\#(v)}{v^2} \;=\; -\frac{(1 + 6v)(1 - v)^2(1 - 2v)^2}{v^2}.
\]
\begin{itemize}
\item On $(0, +\infty)$, $F_c'(v) \le 0$ everywhere with strict inequality away from $\{1/2, 1\}$, so $F_c$ is strictly decreasing on $(0, +\infty)$ and has at most $1$ root there (counted with multiplicity) unless $F_c(1) = 0$ ($c = -\frac{23}{3}$, where $f_{-23/3}(z) = (z-1)^3(z^2 - \frac{14}{3}z + 6)$ has quadratic discriminant $-\frac{20}{9} < 0$) or $F_c(1/2) = 0$ ($c = -\frac{185}{24}$, where $f_{-185/24}(z) = (z-2)^3(z^2 - \frac{41}{24}z + \frac{3}{4})$ has quadratic discriminant $-\frac{47}{576} < 0$).
\item On $(-\infty, 0)$, $F_c'(v) > 0$ on $(-\infty, -1/6)$ and $F_c'(v) < 0$ on $(-1/6, 0)$, so $F_c$ has a unique local maximum at $v = -1/6$ and hence at most $2$ roots on $(-\infty, 0)$ (counted with multiplicity, since a double root at $v = -1/6$ is the unique root on $(-\infty, 0)$).
\end{itemize}
Thus for every $c \notin \{-\frac{23}{3}, -\frac{185}{24}\}$, $f_c$ has at most $1 + 2 = 3 < 5$ real roots (counted with multiplicity), and at $c \in \{-\frac{23}{3}, -\frac{185}{24}\}$ it explicitly has $2$ non-real roots (Figure~\ref{fig:nonext-conj22}(a)), a contradiction.

\medskip\noindent\emph{Case 2 ($\alpha \neq 0$).}
Substitute $t = r^{4/5} w$ for $r > 0$. For every $2 \le k \le 5$, the $k$-th term of $W_r(r^{4/5} w)$ has order $r^{k + (d-k)\cdot 4/5} = r^{(4d+k)/5}$, which is strictly maximal at $k = 5$ (order $r^{(4d+5)/5}$), matching the leading order of $-d r \alpha t^d = -d\alpha r^{(4d+5)/5} w^d$. Meanwhile, the $k = 0$ term $t^d$ has order $r^{4d/5} = o(r^{(4d+5)/5})$ and every lower term $-d r c_j t^{d-j}$ ($j \ge 1$) has order $r^{(4d+5-4j)/5} = o(r^{(4d+5)/5})$. Since $\binom{d}{5}\frac{\tilde{a}_5(g_d)}{1 - 5}(-1)^5 = \frac{24}{-4}(-1) = 6$, dividing $W_r(r^{4/5} w)$ by $r^{(4d+5)/5}$ as $r \to +\infty$ yields the uniform limit
\[
-d\alpha\, w^d + 6\, w^{d-5} \;=\; w^{d-5}\bigl(-d\alpha\, w^5 + 6\bigr),
\]
which has $4$ simple non-real roots on $|w| = (6/(d|\alpha|))^{1/5}$, contradicting real-rootedness of $W_r$ by Hurwitz's theorem.
\end{proof}

\begin{remark}[Exact quintic diagonal-extendability boundary on $\Delta_5$]\label{rem:quintic-face}
The same reversal calculation explains Figure~\ref{fig:before-after}(b). On the $2$-dimensional quintic root-simplex face $\Delta_5 = \{(r_1, r_2, w, w) : r_1 \ge r_2 \ge w > 0,\; r_1 + r_2 + 2w = 1\}$, any polynomial $f(t) = t^5 + c t^4 + \sum_{k=2}^5 \frac{-a_k}{k-1} t^{5-k}$ with nonnegative roots and $\delta_5(f) = g(t) = (t+1)(t-r_1)(t-r_2)(t-w)^2$ must vanish to order~$3$ at~$w$~\cite[Lemma~5.6]{BLS2025}, which uniquely fixes $c$ and factors $f(t) = (t - w)^3(t^2 + B t + C)$ with $C = \frac{r_1 r_2}{4w} > 0$ and
\[
12 w^2 B \;=\; (r_1 r_2 - 4w) + 4w(r_1 r_2 + 2w) \;=\; (1 + 4w)\, r_1 r_2 - 4w(1 - 2w).
\]
Substituting $r_2 = 1 - r_1 - 2w$ simplifies the quadratic discriminant to
\[
B^2 - 4C \;=\; \frac{F_1\, F_2\, F_3}{144\, w^4},
\]
where $F_1 := (1 + 4w)r_1 - 4w(1 - 2w)$, $F_2 := 1 - 2w - (1 + 4w)r_1$, and $F_3 := r_1 r_2 - 4w$. For $w = \frac{1}{4}$ ($r_1 = r_2 = w = \frac{1}{4}$), $f(t) = (t - \frac{1}{4})^5$ directly extends~$g$. For $w \in (0, \frac{1}{4})$ on $\Delta_5$ ($r_1 \ge \frac{1-2w}{2}$), we have $F_1 \ge \frac{1}{2}(1-2w)(1-4w) > 0$ and $12 w^2 B > F_3$ strictly. If $r_1 \ge \frac{1-2w}{1+4w}$ ($F_2 \le 0$), then $r_2 \le \frac{4w(1-2w)}{1+4w}$ and $r_1 < 1$, whence $12 w^2 B < 0$ (so $B < 0$ and $F_3 < 0$), giving $B^2 - 4C \ge 0$ and two strictly positive roots (counted with multiplicity) of $t^2 + Bt + C$. Conversely, if $r_1 < \frac{1-2w}{1+4w}$ ($F_2 > 0$), then either $F_3 < 0$ (giving $B^2 - 4C < 0$, non-real roots) or $F_3 \ge 0$ (giving $12 w^2 B > F_3 \ge 0$, so $B > 0$ and $C > 0$, leaving no nonnegative roots). Thus diagonal extendability on $\Delta_5$ holds if and only if $r_1 \ge \frac{1-2w}{1+4w}$; integrating over $w \in [0, \frac{1}{4}]$ shows that a fraction $6\ln 2 - \frac{7}{2} \approx 65.9\%$ of $\Delta_5$ lies outside the diagonally extendable cone.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:conj22}]
Set $t(x) := \te_1^{\,n}(x)$ and
\[
s(x) \;:=\; \te_1^{\,n}(x)^2 - \te_2^{\,n}(x) \;=\; \frac{1}{n^2(n-1)}\sum_{1 \le i < j \le n} (x_i - x_j)^2,
\]
an explicit rational sum of squares satisfying $D_{\one} s = 0$ and $s(x) > 0$ for all $x \notin \RR\one$. Writing any $x \in \RR^n$ as $x = y + t\one$ with $\te_1^{\,n}(y) = 0$ and $\te_2^{\,n}(y) = -s(x)$, we have $\te_2^{\,n}(y + u\one) = u^2 - s(x)$, so
\[
p_{n,d}(y + u\one) \;=\; 2 u^d - u^{d-2}\bigl(u^2 - s(x)\bigr) \;=\; u^{d-2}\bigl(u^2 + s(x)\bigr).
\]
Whenever $x \notin \RR\one$, $s(x) > 0$, so $u \mapsto p_{n,d}(y + u\one)$ has non-real roots $u = \pm i\sqrt{s(x)}$; hence $p_{n,d}$ is not hyperbolic with respect to $\one$.

On the other hand, since $D_{\one} t = 1$ and $D_{\one} s = 0$, direct differentiation of $p_{n,d} = t^d + s t^{d-2}$ gives $D_{\one} p_{n,d} = d t^{d-1} + (d - 2) s t^{d-3}$ and $D_{\one}^2 p_{n,d} = d(d-1) t^{d-2} + (d-2)(d-3) s t^{d-4}$ (the second term vanishing identically when $d = 3$), whence
\[
\Delta_{\one,\one} p_{n,d}(x) \;=\; (D_{\one} p_{n,d})^2 - p_{n,d} D_{\one}^2 p_{n,d} \;=\; d\, t^{2d-2} + (2d - 6)\, s\, t^{2d-4} + (d - 2)\, s^2\, t^{2d-6}.
\]
Because $d > 0$, $2d - 6 \ge 0$, $d - 2 > 0$, and $s(x)$ is a rational sum of squares, $\Delta_{\one,\one} p_{n,d}(x)$ is an explicit rational sum of squares for every $d \ge 3$ and $n \ge 2$ (Figure~\ref{fig:nonext-conj22}(b)).
\end{proof}

\begin{remark}[Status of Conjecture~2.2 ($\Rightarrow$) and Conjecture~2.3]
As Blekherman, Lindberg, and Shu note~\cite[Section~4.3]{BLS2025}, a sufficient condition for $\Delta_{\one,\one} p \ge 0$ to imply hyperbolicity of $p$ is that $D_{\one} p$ is hyperbolic and square-free; for $p_{n,d}$ in Theorem~\ref{thm:conj22}, $D_{\one} p_{n,d}(y + u\one) = u^{d-3}(d u^2 + (d-2)s)$ itself has non-real roots. The forward implication of Conjecture~2.2---whether $\Delta_{\one,\one} p_g$ is a sum of squares for every hyperbolic $p_g \in \GG_{n,d}$ in degrees $d \ge 4$---and Conjecture~2.3 remain open.
\end{remark}

\begin{figure}[t]
\centering
\begin{minipage}[b]{0.48\textwidth}
\centering
\begin{tikzpicture}[font=\small]
  \begin{axis}[
    width=7.1cm, height=4.6cm,
    xmin=-0.62, xmax=1.45, ymin=-26, ymax=17.5,
    xlabel={$v$}, ylabel={$F_0(v)$},
    xlabel style={font=\footnotesize, yshift=2pt},
    ylabel style={font=\footnotesize, yshift=-4pt},
    tick label style={font=\scriptsize},
    title={(a) Thm.~\ref{thm:nonext}: $F_0(v) = v^{-1} + 23v - 33v^2 + \frac{68}{3}v^3 - 6v^4$},
    title style={font=\scriptsize\bfseries},
    axis lines=box,
    xtick={-0.5, 0, 0.5, 1.0},
    ytick={-20, -10, 0, 10},
    clip=true
  ]
    \addplot[thin, black!30] coordinates {(-0.62,0) (1.45,0)};
    \addplot[thin, black!30] coordinates {(0,-26) (0,15)};
    \addplot[domain=-0.52:-0.04, samples=120, very thick, CurveBlue] {1/x + 23*x - 33*x^2 + (68/3)*x^3 - 6*x^4};
    \addplot[domain=0.075:1.42, samples=140, very thick, CurveBlue] {1/x + 23*x - 33*x^2 + (68/3)*x^3 - 6*x^4};
    \addplot[only marks, mark=*, mark size=2.1pt, color=DisprovedRed] coordinates {(-0.1667, -10.8596) (0.5, 7.7083) (1.0, 7.6667)};
    \addplot[dashed, thin, DisprovedRed!70] coordinates {(-0.62, 7.68) (1.45, 7.68)};
    \addplot[dashed, thin, AccentGold!85] coordinates {(-0.62, -10.86) (1.45, -10.86)};
    \node[font=\scriptsize, text=DisprovedRed, anchor=south] at (axis cs:0.78, 8.8) {inflections $v = 1/2, 1$};
    \node[font=\scriptsize, text=AccentGold!90!black, anchor=west] at (axis cs:0.10, -14.2) {max at $v = -\frac{1}{6}$};
    \node[font=\scriptsize, text=black!75, anchor=center] at (axis cs:-0.32, -4.5) {$\le 2$ roots};
    \node[font=\scriptsize, text=black!75, anchor=center] at (axis cs:0.85, 2.5) {$\le 1$ root};
  \end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[b]{0.48\textwidth}
\centering
\begin{tikzpicture}[font=\small]
  \begin{axis}[
    width=7.1cm, height=4.6cm,
    xmin=-1.35, xmax=1.35, ymin=-2.6, ymax=5.4,
    xlabel={$u$}, ylabel={Value along $y + u\one$},
    xlabel style={font=\footnotesize, yshift=2pt},
    ylabel style={font=\footnotesize, yshift=-4pt},
    tick label style={font=\scriptsize},
    title={(b) Thm.~\ref{thm:conj22}: $p_{n,3}$ vs.\ $\Delta_{\one,\one} p_{n,3}$ ($s = \frac{1}{2}$)},
    title style={font=\scriptsize\bfseries},
    axis lines=box,
    xtick={-1, 0, 1},
    ytick={-2, 0, 2, 4},
    legend pos=north west,
    legend style={font=\scriptsize, draw=black!25, fill=white, fill opacity=0.92}
  ]
    \addplot[thin, black!30, forget plot] coordinates {(-1.35,0) (1.35,0)};
    \addplot[thin, black!30, forget plot] coordinates {(0,-2.6) (0,5.4)};
    \addplot[domain=-1.3:1.3, samples=120, very thick, DisprovedRed] {x*(x^2 + 0.5)};
    \addlegendentry{$p_{n,3}(y+u\one) = u(u^2+s)$}
    \addplot[domain=-1.18:1.18, samples=120, very thick, densely dashed, ProvedGreen] {3*x^4 + 0.25};
    \addlegendentry{$\Delta_{\one,\one} p_{n,3} = 3u^4 + s^2 > 0$}
    \addplot[only marks, mark=*, mark size=2.2pt, color=DisprovedRed] coordinates {(0, 0)};
    \node[font=\scriptsize, text=DisprovedRed!85!black, anchor=west] at (axis cs:0.15, -1.25) {only $1$ real root};
    \draw[->, thin, DisprovedRed!80!black] (axis cs:0.35, -0.95) -- (axis cs:0.04, -0.10);
  \end{axis}
\end{tikzpicture}
\end{minipage}
\caption{Visualizing Theorems~\ref{thm:nonext} and~\ref{thm:conj22}.
\textbf{(a)}~Graph of $F_0(v) = v^{-1} + 23v - 33v^2 + \frac{68}{3}v^3 - 6v^4$: any horizontal line $y = -c$ intersects the negative branch at most twice (unique maximum at $v = -1/6$) and the strictly decreasing positive branch at most once (except at the two triple-root inflections $v = 1/2, 1$, which yield quadratic factors with negative discriminant), visually proving Theorem~\ref{thm:nonext}.
\textbf{(b)}~For $p_{n,3}(x) = 2\te_1^3 - \te_1\te_2$ along any off-diagonal slice ($s = \frac{1}{2}$), $p_{n,3}(y + u\one) = u(u^2 + s)$ has only one real root ($u = 0$), yet $\Delta_{\one,\one} p_{n,3} = 3u^4 + s^2$ is a strictly positive explicit rational sum of squares.}
\label{fig:nonext-conj22}
\end{figure}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} settles the classification of hook-shaped symmetric hyperbolic polynomials and diagonal $0$-sum hyperbolicity preservers in all degrees $d \ge 1$ and all $n \ge d$, revealing a clean conceptual separation between degrees $d \le 4$ and $d \ge 5$. In degrees $d \le 4$, every diagonal $0$-sum hyperbolicity preserver extends to a full diagonal P\'olya--Schur preserver on $\RR[t]_n$; from degree $d = 5$ onward, Theorem~\ref{thm:nonext} shows that $0$-sum hyperbolicity preservation breaks free not only from diagonal P\'olya--Schur extensions, but from all linear hyperbolicity preservers on $\RR[t]_d$. Nevertheless, the single-slice root criterion survives intact in every degree, and interior hook-shaped hyperbolic hypersurfaces retain global real projective smoothness away from $\{e_1(y) = 0\}$ (Theorem~\ref{thm:smoothness}).

Two major questions posed by Blekherman, Lindberg, and Shu~\cite{BLS2025,Shu2023} remain open:
\begin{enumerate}
\item \emph{Forward Conjecture~2.2 ($\Rightarrow$, $d \ge 4$):} If $p_g \in \GG_{n,d}$ ($d \ge 4$) is symmetric hyperbolic, is $\Delta_{\one,\one} p_g(x)$ always a sum of squares in $\RR[x_1,\dots,x_n]$? Theorem~\ref{thm:smoothness}(4) already establishes the slice-wise positive semidefinite B\'ezoutian decomposition $\Delta_{\one,\one} p_g(x - t\one) = \frac{1}{d} B(P', -Q)(t,t) + \frac{1}{d}(P'(t))^2 \ge 0$; upgrading this univariate Hermite--Biehler matrix to a global polynomial matrix SOS remains a compelling problem.
\item \emph{Conjecture~2.3:} For a symmetric hyperbolic $p \in \GG_{n,d}$, is its associated operator extendable if and only if $p$ is weakly SOS-hyperbolic?
\end{enumerate}

A third open direction emerges naturally from our algebraic structure. For any $g(t) = (t + S)\prod_{i=1}^{d-1}(t - r_i) \in \HH_{+,0,d}$ ($r_i \ge 0$, $S = \sum_{i=1}^{d-1} r_i$) and any index $a \in \{1,\dots,d-1\}$, let $q_a(t) := \prod_{j \neq a}(t - r_j)$ and $\tilde{g}_a(t) := (t + (S - r_a)) q_a(t) \in \HH_{+,0,d-1}$. Since $g(t) = t\,\tilde{g}_a(t) - r_a S\, q_a(t)$ identically, Lemma~\ref{lem:subspace} and the identity $T_{t\tilde{g}_a}(h) = t\, T_{\tilde{g}_a}(h'/d)$ give the exact \emph{one-root-peeling identity}
\begin{equation}\label{eq:one-root-peeling}
T_g(h)(t) \;=\; t \cdot T_{\tilde{g}_a}\!\left(\frac{h'}{d}\right)(t) \;+\; \frac{r_a S}{d(d-1)}\,\bigl(q_a \star_{d-2} D(h)\bigr)(t).
\end{equation}
Motivated by the sign-alternation structure of~\eqref{eq:one-root-peeling}---which holds unconditionally for $d = 3$ and for $\tilde{g}(t) = (t + (d-2))(t - 1)^{d-2}$ in all $d \ge 2$---we suspect the following interlacing phenomenon holds in all degrees.

\begin{conjecture}[One-root-peeling interlacing]\label{conj:orp}
Let $d \ge 4$, let $\tilde{g}(t) = (t + S') q(t) \in \HH_{+,0,d-1}$ with $q(t) = \prod_{j=1}^{d-2}(t - r_j)$ ($r_j \ge 0$, $S' = \sum_{j=1}^{d-2} r_j$), and let $h \in \HH_{d,0}$ be monic with $h(t) \not\equiv t^d$. Then the degree-$(d-2)$ polynomial $-\frac{1}{d(d-1)}\bigl(q \star_{d-2} D(h)\bigr)$ weakly interlaces the degree-$(d-1)$ polynomial $T_{\tilde{g}}(h'/d)$ (i.e., every real linear combination of the two is real-rooted).
\end{conjecture}

By an immediate sign-change argument on~\eqref{eq:one-root-peeling}, a proof of Conjecture~\ref{conj:orp} would yield a second, purely inductive proof of Theorem~\ref{thm:main}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}